%% file: orbits.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={How well can moving orbits follow the Möbius function?},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\cL}{\mathcal L}

\newcommand{\ov}[1]{\overline{#1}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\htop}{h_{\rm top}}

\newcommand{\HH}{\mathsf H}
\newcommand{\II}{\mathsf I}
\newcommand{\KL}{\mathsf D}

\newcommand{\var}{\operatorname{Var}}

\begin{document}
\begin{center}
{\LARGE\bfseries How well can moving orbits\\[3pt]
follow the M\"obius function?\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Fix a compact metric dynamical system of topological entropy $h$.
An observer uses one continuous function of modulus at most one and
may start a new orbit on each of a sequence of intervals of lengths
tending to infinity. For the M\"obius function the supremal mean
correlation, even with absolute values on the intervals, is
$\rho I^{-1}(\min\{h/\rho,\log 2\})$, where $\rho=6/\pi^2$ and
$I(z)$ is the relative entropy of a sign of mean $z$ with respect
to a fair sign. We use Vojdanovski's ordinary Chowla theorem.
The same formula holds with $\rho=1$ for Liouville and for a
product of four Liouville signs. No fixed observable attains the
interior of the curve. We prove a general result for independent
uniform phases multiplied by stationary amplitudes. For a list of $K$ words of length $H$ we require
the selected index to be uniform even given all the amplitudes.
Suppose $(\log K)/H$ is bounded away from zero. We couple the
score to a draw from the top fraction $1/K$ of phase assignments
with an error having a bounded exponential moment. Using the
entropy curve with $\log K-\tfrac12\log H$ in place of $\log K$
gives a bounded error in total expected score. With $\lfloor 2^{\rho H}\rfloor$ words for a M\"obius block of length
$H$, the optimal mean loss per letter is asymptotic to an explicit
constant times $H^{-3/4}/\log H$. We use the squarefree limit laws of
Gorodetsky, Mangerel and Rodgers to describe the loss on sliding
blocks. Arithmetic frequencies are taken at fixed $H$ first.
\end{abstract}

\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.35em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\input{question}

\input{transport}
\input{amplitude}
\input{moving}
\input{information}
\input{interior}
\input{realization}
\input{unknown}
\input{signs}
\input{single}
\input{threshold}

\input{references}

\end{document}

%% file: question.tex
\section{A correlation at a prescribed entropy}\label{sec:question}

A sequence of signs has to guess $\mu(n)$, with no credit or
penalty at a zero. How much can it gain if its words of length $H$
come from a list of about $e^{hH}$ possibilities? A first count
suggests an answer. On a fixed support of size $m$, a given word
matches all but at most $k$ of the signs in
\begin{equation}\label{eq:ball}
                 \sum_{j=0}^k \binom mj
\end{equation}
of the $2^m$ assignments. Each error costs two units of correlation.
When $k/m$ is close to $(1-z)/2$, $0\le z\le1$, the logarithm
of this fraction of assignments is $-mI(z)+o(m)$, where
\[
 I(z)=\frac{1+z}{2}\log(1+z)+\frac{1-z}{2}\log(1-z).
\]
We use natural logarithms and $0\log0=0$.
Writing $\rho=6/\pi^2$, we expect $m\sim\rho H$. The count suggests
that a gain of $\rho z$ per letter requires $h\ge\rho I(z)$.

Now the list has to come from a dynamical system chosen by someone
else. We have to use one continuous observable for arbitrarily long
words. There is no reason for the words obtained from a particular
observable to resemble an efficient list of guesses. In fact, as
we will see, at intermediate entropies no one observable can be
fully efficient. We ask whether the count still gives the supremum.

\subsection{The choice of orbits}

Throughout, $X$ is a nonempty compact metric space and $T:X\to X$
is continuous. It need not be invertible. Put $h=\htop(T)$,
possibly infinite. Write $\D$ for the closed complex unit disk.
Fix $f\in C(X,\D)$, a sequence of integer cut points and a point
for each interval,
\begin{equation}\label{eq:pieces}
 1=b_1<b_2<\cdots,\qquad I_j=[b_j,b_{j+1}),\qquad
 b_{j+1}-b_j\to\infty,\qquad x_j\in X .
\end{equation}
For a sequence $a:\N\to\D$ the score on a finite set $J$ of positive
integers with weights $w_n>0$ and $W=\sum_{n\in J}w_n>0$ is
\begin{equation}\label{eq:abs}
 Q(J)=\frac1W\sum_j\abs{\sum_{n\in J\cap I_j} w_n a(n)
                         \ov{f(T^{n-b_j}x_j)}}.
\end{equation}
Write $Q_0(J)$ for the score with the real part in place of
each absolute value. The points may be chosen with full knowledge
of $a$. This is a question about correlation, with no causality
requirement. We use either of the limits
\begin{align}
 &J=[1,N]\cap\N,\quad w_n=1,\quad N\to\infty,\label{eq:ces}\\
 &J=(U,V]\cap\N,\quad w_n=1/n,\quad 1\le U<V,\quad V/U\to\infty .
                                                        \label{eq:har}
\end{align}
The endpoints in \eqref{eq:har} are real.
The difference between $W$ and $\log(V/U)$ is at most one,
so the latter normalization gives the same conclusions.

\begin{thm}\label{thm:main}
Let $a=\mu$ and $\rho=6/\pi^2$. For every $(X,T)$ as above,
\begin{equation}\label{eq:binary}
 \sup_{f,(b_j),(x_j)}\limsup Q(J)
    = C_\rho(h):=\rho I^{-1}\!\big(\min\{h/\rho,\log 2\}\big).
\end{equation}
This holds for both \eqref{eq:ces} and \eqref{eq:har}.
It also holds with $\rho=1$ for the Liouville function
$\lambda(n)=(-1)^{\Omega(n)}$, where prime factors are counted
with multiplicity, and for
\begin{equation}\label{eq:quartic}
   a(n)=\lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2).
\end{equation}
The following refinements hold in each case.
\begin{enumerate}
 \item There is a nondecreasing function $g:\N\to\N$ tending to
 infinity, depending only on $a$. Fix any cuts as in \eqref{eq:pieces}
 with $|I_j|\le g(b_j)$ eventually. The supremum over $f,(x_j)$
 is still \eqref{eq:binary}, even if $f$ is real and one requires
 $Q$ and $Q_0$ to have the same limit in both averaging schemes.
 \item If $0<h<\rho\log 2$, every fixed $f$ satisfies
 \[
        \sup_{(b_j),(x_j)}\limsup Q(J)< C_\rho(h).
 \]
\end{enumerate}
\end{thm}

In particular, for \eqref{eq:quartic} and $h=I(1/2)$, every
system of that entropy allows scores as close to $1/2$ as desired.
The cut points can be set recursively by $b_{j+1}=b_j+g(b_j)$
before the system is specified. The number $I(1/2)=0.130812\ldots$
is in nats, or about $0.189$ bits per site. At zero entropy the
theorem gives orthogonality, even with the restarts and the absolute
values. At the other endpoint, Section~\ref{sec:single} gives an
example attaining the full gain $\rho$ at entropy exactly
$\rho\log2$ with just one orbit. We also compute the supremum when
the guesses must form a single binary Toeplitz sequence of entropy
at most $h$.

\subsection{The transition at full gain}

Return to the finite list in \eqref{eq:ball}. For a block
$(\mu(n+i))_{1\le i\le H}$ let $m$ be its number of nonzero
letters. A dictionary consists of $K$ words $w_j\in\{-1,1\}^H$,
the same for every $n$. Its total loss is
\[
  D_K(n,H)=m-\max_{1\le j\le K}
                  \sum_{i=1}^H\mu(n+i)w_{j,i}.
\]
Probabilities and expectations refer to the limiting frequencies
of the blocks as $n$ is sampled according to \eqref{eq:ces} or
\eqref{eq:har}, at fixed $H$. These frequencies coincide.
Only then do we let $H$ grow. Put
\[
 A=\frac{\zeta(3/2)}{\pi}\prod_{p\ {\rm prime}}
       \left(1-\frac{3}{p^2}+\frac{2}{p^3}\right),\qquad
 \sigma_H=\sqrt A\,H^{1/4},\qquad
 K_H(u)=\left\lfloor 2^{\rho H+u\sigma_H}\right\rfloor .
\]

\begin{thm}\label{thm:critical}
Take $\rho=6/\pi^2$, $u\in\R$ fixed and $K=K_H(u)$.
For a standard normal variable $Z$,
\begin{equation}\label{eq:critical}
 \max_w \Pp(D_K=0)\ \longrightarrow\ \Pp(Z\le u),\qquad
 \min_w \E D_K\ \sim\
       \frac{8\log 2}{3}\,\frac{\sigma_H}{\log H}\,\E(Z-u)_+ .
\end{equation}
One ordered list at each $H$, used by taking its first $K$
words, attains both asymptotics for every fixed $u$. The same
asymptotics can be attained if the selected index must be exactly
uniform conditional on the entire support of the block, using
randomization. In that case the loss is computed with the
selected word.
\end{thm}

There is a useful comparison at fixed $0<h<\rho\log2$.
Take $K=\lfloor e^{hH}\rfloor$ and let $t>0$ satisfy
$\rho I(\tanh t)=h$. Then the best expected score per site is
\begin{equation}\label{eq:before}
        C_\rho(h)-\frac{\log H}{2tH}+O(1/H)
\end{equation}
even with the uniform index requirement. We prove this in
Corollary~\ref{cor:below}. This expansion is for fixed $h$.
At saturation $t$ ceases to be finite, and the fluctuation of
the support becomes decisive.

At $u=0$, half the blocks can be read perfectly in the limit.
The best mean score per site is
\[
 \rho-\left(\frac{8\log 2}{3}\sqrt{\frac{A}{2\pi}}+o(1)\right)
                       \frac{1}{H^{3/4}\log H}.
\]
To see the source of the constant, suppose $m$ exceeds $\log_2K$
by a positive multiple of $H^{1/4}$. For $k$ of order
$H^{1/4}/\log H$, the logarithm of \eqref{eq:ball} is asymptotic
to $k\log(H/k)\sim(3/4)k\log H$. Equating this to
$(m-\log_2 K)\log2$ and charging two units per error gives the
factor $8\log2/3$.
The same estimate that gives \eqref{eq:before} works through
this transition. For any fixed $h_0>0$ and $\log K\ge h_0 H$,
Theorem~\ref{prop:interior} puts the optimal expected total
score, given the support of size $m>0$, within $O_{h_0}(1)$ of
\[
      m I^{-1}\left(\min\left\{\frac{\log K-\tfrac12\log H}{m},
                                         \log 2\right\}\right)
\]
for all sufficiently large $H$. One list works on all supports.
We apply the correction to the budget before optimizing.

Section~\ref{sec:threshold} uses this estimate to find a further
term in the loss given the observed count of active sites. For
overlapping blocks we obtain a limiting process involving the
positive parts of increments of fractional Brownian motion with
Hurst parameter $1/4$. The largest increment also gives the
threshold for reading all the blocks in a window perfectly.

\subsection{What the two questions have in common}

To build the observable in Theorem~\ref{thm:main}, we will use a
Bernoulli factor of the given system. The factor supplies a stream
of independent labels. The best index for a word, however, can be
very far from uniform, and the supports of successive M\"obius
blocks need not be independent. We want to select indices that are
uniform even given all the supports. Then we can arrange that
indices on disjoint blocks are independent. Their law will agree
exactly with that of labels read from the factor.

Here is the finite statement that makes this possible. For a fixed
support of size $m$, order the $2^m$ assignments by their score
against the all-positive word. Let $T_K(m)$ be the average of the
top fraction $1/K$, splitting a tie or taking part of an atom if
needed. No dictionary and selection rule can have a higher expected
score on independent fair signs. Indeed, the componentwise product
of the signs and the selected word on the support has point masses
at most $K2^{-m}$. On the other hand, if $K\ge e^{h_0H}$ for
some $h_0>0$, Theorem~\ref{thm:dictionary} below gives one list
working on every support, with expected score at least
$T_K(m)-O_{h_0}(1)$ and exactly uniform selected index.
The bound is on the total over $H$ letters. Thus one can use it
even at the scale of the second estimate in \eqref{eq:critical}.

In fact we can couple the score to a random draw from the top
fraction with a bounded exponential moment of the absolute error.
This lets us control many overlapping blocks at once.
Section~\ref{sec:transport} proves the requisite transport estimate
by smoothing a mixture of random translates. The walk used for
smoothing moves a bounded mean distance in the entire block at
each step, while decreasing the energy at high frequencies by
a fixed factor. The proof applies to all roots of unity and to
the circle.

\subsection{Related results and inputs}

The vanishing of \eqref{eq:abs} for all choices in
\eqref{eq:pieces} and all $f$ in the ordinary setting is the
strong MOMO property relative to $a$ (MOMO stands for mean
orthogonality of moving orbits). The usual formulation stops at
cut points. Vanishing there implies vanishing at intermediate
points by allowing extra cuts, or by the equivalent short interval
formulation. For the implication from Chowla to Sarnak's
orthogonality at zero entropy see \cite[Theorem 4.10]{EKLR1}.
El Abdalaoui, Ku{\l}aga-Przymus, Lema\'nczyk and de la Rue
\cite[Corollary 15]{EKLR2} showed, assuming Chowla for $\lambda$,
that no system of positive entropy has strong MOMO relative to
$\lambda$. See also the positive entropy obstruction of
Kanigowski, Ku{\l}aga-Przymus, Lema\'nczyk and de la Rue
\cite[Section 6, in particular Lemma 6.4]{KKLR}. For a single orbit, Downarowicz
and Serafin \cite[Theorem 3.1]{DS1}, \cite[Theorem 2.2]{DS2} constructed systems
of large entropy with orthogonality along entire orbits.

The use of joinings to measure correlation is developed by Conze,
Downarowicz and Serafin \cite[Section 2]{CDS}. For a characterization
of strong MOMO by joinings, including an auxiliary phase, see
Aaronson, Danilenko, Ku{\l}aga-Przymus and Lema\'nczyk
\cite[Proposition 1.4]{ADKL}. For the relation between finite-block
transport and optimal joinings with two prescribed marginals
see O'Connor, McGoff and Nobel \cite[Proposition 2]{OMN}.
We compute the size of the correlation for each
given system. We also prove a statement about the order of
choices. One may require all sufficiently slowly growing partitions
to work, and we compute the loss if one
observable has to serve for a whole family of stationary amplitude
laws. The extremal obstruction already occurs for binary masks
that change very rarely.

The function $I$ comes from binary rate-distortion theory
\cite{Shannon}. For Haar measure on compact groups see Harremo\"es
\cite[Theorem 11]{Har}. The process formulation of coding with a
fidelity criterion goes back in particular to Gray, Neuhoff and
Omura \cite{GNO}. Our use of an upper fraction of the scores is
related to the one-shot average distortion bounds of Elkayam and
Feder \cite[Theorems 2, 7 and 8]{EF}. For a prescribed output law under
randomized quantization see Saldi, Linder and Y\"uksel
\cite{SLY}. Here the words belong to a deterministic list,
with arbitrary repetitions allowed. We prescribe the law of the
\emph{index} given the amplitudes. This law has to be exact for
the stationary coupling.

Logarithmic losses of the form in \eqref{eq:before} are classical
in fixed-rate coding. For mean distortion of memoryless sources
see Zhang, Yang and Wei \cite{ZYW} and Yang and Zhang \cite{YZ}.
For the distinct criterion of an allowed probability of exceeding
a distortion level see Kostina and Verd\'u \cite{KV} and Tan
\cite{Tan}. We will need an estimate to bounded error in total
score that works simultaneously on a range of deterministic
amplitude vectors, with the same list and an exactly uniform
index. We also need the dependence of the score on the arithmetic
support in order to pass to sliding blocks.

Three arithmetic facts enter. Ordinary cancellation on fixed affine
forms is taken from Vojdanovski \cite[Theorem 1]{V}. The limiting
law of the support follows by periodic approximation. For its
fluctuations we use Gorodetsky, Mangerel and Rodgers \cite{GMR}.
Theorem~\ref{thm:main} uses only the first two facts. We give
the arithmetic deductions in Section~\ref{sec:signs} so the
preceding argument can also be read for any sequence with the
specified limiting laws. We use no quantitative rate in the
ordinary Chowla theorem.

%% file: transport.tex
\section{One list for every amplitude vector}\label{sec:transport}

Let $G=\T=\{z\in\C:|z|=1\}$ or let $G$ consist of the $q$th
roots of unity, $q\ge2$. Write $U_H$ for Haar probability on
$G^H$, with $U_1$ also denoted by $U_G$. Products and quotients
of words are coordinatewise. For $m=(m_i)_{1\le i\le H}\in[0,1]^H$
set
\[
 S_m(z)=\sum_{i=1}^H m_i\Re z_i,\qquad
 T_K(m)=\max_{\substack{0\le D\le K\\ \int D\dd U_H=1}}
                        \int S_m D\dd U_H .
\]
Here $K\ge1$ is an integer. An optimizer puts density $K$ above a
threshold and zero below, using a suitable constant at the threshold.
Indeed, subtract the threshold from the score when comparing its
integral against two probability densities. For a binary mask and
$G=\{-1,1\}$ this agrees with the upper fraction in
Section~\ref{sec:question}, where $m$ denoted just the size of
the support.

Let $Q_m(v)$ be the decreasing quantile of $S_m$ under $U_H$,
\[
 Q_m(v)=\sup\{s: U_H(S_m\ge s)\ge v\},\qquad 0<v<1 .
\]
For $V_K$ uniform on $(0,1/K)$ the random score $Q_m(V_K)$ has
mean $T_K(m)$. We call its distribution the upper fraction law.
Indeed a uniform rank gives the original score distribution, and
restriction to this interval of ranks implements precisely the
splitting of the threshold atom.

Given an ordered list $w$ of words in $G^H$ and $X\sim U_H$, set
\[
 A_{w,K}(m)=\E\max_{1\le j\le K}S_m(X/w_j),\qquad
 B_{w,K}(m)=\max\ \E S_m(X/w_J).
\]
In the second maximum take all joint distributions of $X,J$ with
the indicated marginal for $X$ and the uniform marginal for $J$
on $\{1,\ldots,K\}$. The maximum exists by compactness.
The index can be selected by a probability kernel given $X$.
We call any selection with the specified marginals balanced.

\begin{thm}\label{thm:dictionary}
For each $h_0>0$ there is a constant $C_0=C_0(h_0)$ with the
following property. For each $H$ and each $G$ there is an infinite
ordered list $w$ such that simultaneously for all $m\in[0,1]^H$
and all integers $K\ge e^{h_0 H}$,
\begin{equation}\label{eq:chain}
 T_K(m)-C_0\le B_{w,K}(m)\le A_{w,K}(m)\le T_K(m).
\end{equation}
The last two inequalities hold for every list. Moreover, for
the list in the theorem there is for each $m,K$ a balanced
selection whose score $S$ can be coupled to the upper fraction
law so that
\begin{equation}\label{eq:exp-score}
                \E\exp\big(a|S-Q_m(V_K)|\big)\le C_0
\end{equation}
for some $a=a(h_0)>0$. If $|G|=q<\infty$ and $m$ is a
binary mask with $l$ ones, the same selection satisfies
\begin{equation}\label{eq:perfect}
         \Pp\{S<l\}\le C_0(q^l/K)^{1/4}\qquad(K\ge q^l).
\end{equation}
A list of independent Haar words works with probability tending to one as
$H\to\infty$, uniformly in $G$.
\end{thm}

The upper bound has a useful feature. Even if $J$ is chosen with
additional information, the law of $X/w_J$ is dominated by
$K U_H$. For a Borel set $E$ use
$\{X/w_J\in E\}\subset\bigcup_{j\le K}\{X\in w_j E\}$.
This proves the last inequality. The middle inequality is immediate.

\subsection{The cost of correcting a mixture}

For the lower bound it is easy to make the index uniform first.
Draw a uniform index, take the word it specifies, and multiply
it by an independent error word from the desired upper fraction.
This gets the score exactly right. What may be wrong is the law
of the resulting source word. We measure the cost of repairing
that law with the distance
\[
 d(x,y)=\sum_{i=1}^H |x_i-y_i|
\]
on $G^H$. The distance and the score are both on the scale of
the whole word. To use the construction at many overlapping
positions we will need more than its mean cost.

\begin{lem}\label{lem:transport}
Let $D$ be a probability density relative to $U_H$ with
$\int D^2\dd U_H\le K$, where $\log K\ge h_0H>0$.
For pairwise independent $W_1,\ldots,W_K$ with law $U_H$, put
\[
 R_W(x)=K^{-1}\sum_{j=1}^K D(x/W_j).
\]
There are $a,C>0$ depending only on $h_0$ such that
\begin{equation}\label{eq:transport}
 \E_W\min_{X\sim U_H,\ Y\sim R_W U_H}
                    \E\big[e^{a d(X,Y)}\mid W\big]\le C .
\end{equation}
The minimum is over couplings for the given list. The bound
still holds if the coupling must satisfy
$\Pp\{X\ne Y\mid W\}=\|R_W-1\|_1/2$.
\end{lem}

The proof mixes both measures by a random walk. In each step
we want a bounded total displacement and a definite decay of
the Fourier coefficients at all but a small number of frequencies.
Updating a single random coordinate works for signs. On the circle
large frequencies may be concentrated in just one coordinate.
We use small movements at several scales to handle these as well.

\begin{proof}
For a single coordinate use the following step law $p$.
At each scale $0\le j\le L=\lfloor 2\log_2 H\rfloor$ put mass
$2^{j/2}/(8H)$ on the uniform probability on the arc of $G$
with arguments in $[0,2\pi 2^{-j})$, symmetrized by inversion.
Put the remaining mass, more than $1/2$, at the identity.
The expected distance moved is $O(1/H)$ since
$\sum_{j\ge0}2^{-j/2}<\infty$. The distance is at most two.
For the product step law $P=p^{\otimes H}$ it follows that
\begin{equation}\label{eq:step}
               \int e^{d(x,1)}\dd P(x)\le B
\end{equation}
for an absolute constant $B$. Here $1$ denotes the identity
word. Each of the $H$ factors in the integral is $1+O(1/H)$.

Use integer frequencies, taking representatives of least absolute
value in the finite case, with a fixed convention at a tie.
The Fourier coefficient of the arc probability has modulus at
most $1/2$ for $|k|\ge2^j$. On the circle the integral gives
the bound $2^j/(\pi |k|)$. On the roots, the geometric sum gives
\[
   \frac{1}{\lceil q2^{-j}\rceil\sin(\pi|k|/q)}
                  \le \frac{2^j}{2|k|}.
\]
For $k\ne0$ use $j=\min(L,\lfloor\log_2|k|\rfloor)$.
Since $\widehat p(k)\ge0$, we obtain for a vector $v$ of
frequencies
\[
         0\le\widehat P(v)
       \le\exp\left(-c\sum_i\min(1,\sqrt{|v_i|}/H)\right)
\]
with an absolute $c>0$.

For $s>0$ the number of frequencies with
$\sum_i\sqrt{|v_i|}<\delta H$ is at most
\[
             \left(e^{s\delta}\sum_{k\in\Z}
                            e^{-s\sqrt{|k|}}\right)^H .
\]
Choose $s$ sufficiently large and then $\delta\in(0,1)$
sufficiently small that this is at most $e^{h_0H/2}$.
Outside this set $\widehat P(v)\le e^{-c\delta}$. For $v\ne0$
pairwise independence gives
$\E_W|\widehat R_W(v)|^2=|\widehat D(v)|^2/K$.
Use $|\widehat D(v)|\le1$ inside the set and
$\sum_v|\widehat D(v)|^2\le K$ outside it. By Parseval, for
the density $R_l=R_W*P^{*l}$ after $l$ steps,
\[
        \E_W\|R_l-1\|_2^2
                       \le e^{-h_0H/2}+e^{-2c\delta l}.
\]
In particular the expected total variation distance
$\E_W\|R_l-1\|_1/2$ is $O(e^{-c' l})$ for $0\le l\le H$
and some $c'>0$ depending only on $h_0$.

We give the coupling step explicitly. It uses the common mass
construction from maximal coupling of Markov chains
\cite{Griff,Pit}. For fixed centers start with the two measures
in \eqref{eq:transport}. Match their common part at time zero.
Advance the two remaining measures by one step and match their
common part again. Continue up to time $H$, then pair any
remaining mass arbitrarily. At each match draw the past paths
on the two sides conditionally on the common endpoint, using the
remaining path measures. Continue the matched paths by the usual
transitions. Thus each full path has its random walk marginal.
These operations use only disintegration on compact metric spaces.
The unmatched mass after time $l$ is exactly $\|R_l-1\|_1/2$.
Indeed the difference of the two measures evolves by convolution
since every removal cancels, and the two residual endpoint
measures are mutually singular after each match.

If paths meet by time $l$, the distance between their initial
points is at most the sum of their path lengths up to that time.
Thus, by \eqref{eq:step}, for $A>2(1+\log B)$ the conditional
probability that this distance exceeds $Al$ is at most
\[
                  \tfrac12\|R_l-1\|_1+2B^l e^{-Al/2}.
\]
The estimate up to $H$ suffices since the diameter is at most
$2H$. Sum the tail bound with weights $e^{aA(l+1)}$ and average
over the centers, taking $aA<\min(c',1)$. This proves
\eqref{eq:transport}. The minimum exists and is measurable.
Indeed each translate of $D$ depends continuously on its center
in $L^1$, by approximation by continuous functions. Thus total
variation on the right of the extra constraint varies continuously.
The mismatch probability is lower semicontinuous under weak
convergence and at least that total variation. This gives a
closed constraint. Taking limits of minimizing plans now gives
lower semicontinuity of the minimum in the centers, with or
without the constraint. The constructed plans satisfy it by
the matching at time zero.
\end{proof}

\subsection{Making the list independent of the amplitudes}

\begin{proof}[Proof of Theorem~\ref{thm:dictionary}]
Use independent Haar words $W_j$. Decrease $a$ if necessary so
that $4a<h_0$. Fix $m,K$. Minimize
\[
   \E\left[\exp\big(a|S_m(X/W_J)-Z|\big)
                      +\mathcal P(S_m(X/W_J))\right]
\]
over joint laws of $X,J,Z$ with the three prescribed marginals
$U_H$, the uniform index law and the upper fraction law.
The penalty $\mathcal P$ is zero except in the setting of
\eqref{eq:perfect}, where $\mathcal P(s)=(K/q^l)^{1/4}\ind_{\{s<l\}}$.
Denote the minimum by $B'(W,m,K)$. It exists by compactness and
is continuous in the words by uniform continuity of the cost.
The extra penalty only occurs on finite groups with discrete
word sets, where it causes no continuity issue.

Take the maximizing density $D$ in the definition of $T_K(m)$,
constant on the threshold. Then $\|D\|_2^2\le K$. Draw a uniform
index $J$ and independently an error word $E$ with density $D$.
Set $Z=S_m(E)$. The word $Y=W_J E$ has density $R_W$.
Use a plan in \eqref{eq:transport} with the extra constraint,
drawing $X$ conditionally on $Y$. Since translations are isometries
and $S_m$ is 1-Lipschitz, $|S_m(X/W_J)-Z|\le d(X,Y)$.

In the case of the penalty, $D$ is $q^l$ times the indicator
of agreement with the identity on the active sites. Thus $Z=l$
and a loss can only occur if $X\ne Y$. By independence of the
centers,
\[
 \E_W\|R_W-1\|_1/2\le\tfrac12\sqrt{\E_W\|R_W-1\|_2^2}
                    =\tfrac12\sqrt{(q^l-1)/K}.
\]
After multiplication by $(K/q^l)^{1/4}$ this is still bounded.
It follows that $\E_W B'(W,m,K)\le C'$ uniformly.

Changing one word changes $B'$ by at most
$(e^{2aH}+K^{1/4})/K$, since we may keep the joint law and
the affected index has probability $1/K$. For $K\ge e^{h_0H}$
this is at most $2K^{-1/2-\delta'}$ for some $\delta'>0$
depending only on $a,h_0$. The bounded differences inequality gives
\[
             \Pp\{ B'(W,m,K)>C'+u\}
                       \le \exp(-u^2 K^{2\delta'}/2)
             \qquad (u>0).
\]
Sum over all $K\ge e^{h_0 H}$ and a grid of $(H+1)^H$ vectors
$m$ with step $1/H$. The resulting bound tends to zero for
$u=1$, since the sum of the tails in $K$ decays faster than
$\exp(-H^2)$. For the finitely many smaller $H$, take $u$
large enough that the sum is less than one.

Rounding $m$ to this grid changes every score by at most one.
It also changes every quantile by at most one, by comparison
of the upper tails. Given $Z$ for the rounded vector, draw its
rank conditionally from the representation by $V_K$, and keep
that rank for the new quantile. This gives \eqref{eq:exp-score}
with at most a factor $e^{2a}$ in the bound. The estimate
\eqref{eq:chain} follows by taking expectations and enlarging
$C_0$. The grid contains every binary mask, so the bound on
the penalty gives \eqref{eq:perfect} for the very same selection.
\end{proof}

For a random vector $m$, use fixed minimizing couplings at grid
points and a measurable choice of rounding. This gives a
measurable rule with an exactly uniform index conditional on $m$.
If some $m_i$ vanish, the input phases at these sites may be drawn
independently. They make no contribution to the score.

%% file: amplitude.tex
\section{Uniform phases with stationary amplitudes}\label{sec:amplitude}

Let $M=(M_i)_{i\in\Z}$ be a stationary process in $[0,1]$ and
let $\xi_i$ be independent Haar variables in $G$, independent of
the whole process $M$. Our source law $\nu$ is the law of
\begin{equation}\label{eq:source}
                     A_i=M_i\xi_i,\qquad i\in\Z .
\end{equation}
Write $S$ for the shift of sequences to the left. We say that $a$
is generic for $\nu$ if, for every continuous function on a finite
block, its average over the blocks in $a$ starting at $1,\ldots,N$
tends to its expectation under $\nu$. We impose no rate. If negative
indices occur, an arbitrary extension to the left is understood.

\subsection{The cost of a bias}

For a probability measure $P$ on $[0,1]$ put
\begin{align}
 \ell(u)&=\log\int_G e^{u\Re z}\dd U_G(z),&
 L_P(t)&=\int\ell(tm)\dd P(m),\nonumber\\
 C(P,h)&=\inf_{t>0}\frac{h+L_P(t)}t\quad(0\le h<\infty),&
 C(P,\infty)&=\int m\dd P(m).                                \label{eq:C}
\end{align}
We suppress $G$ in this notation. For instance, with $G=\{-1,1\}$
and $P=(1-\rho)\delta_0+\rho\delta_1$,
\[
              L_P(t)=\rho\log\cosh t,\qquad C(P,h)=C_\rho(h)
\]
for $\rho>0$. Indeed $I(\tanh t)=t\tanh t-\log\cosh t$.

For general $G$, the phase law with density $\exp(u\Re z-\ell(u))$
has mean real part $\ell'(u)$ and relative entropy
\[
                       J(u)=u\ell'(u)-\ell(u)
\]
with respect to $U_G$. It is the law obtained by exponential
tilting towards $1$. Write $p=P((0,1])$ and define the saturation
rate by
\[
 s(P)=
 \begin{cases}
  0                       & p=0,\\
  p\log q                & p>0,\ |G|=q<\infty,\\
  \infty                 & p>0,\ G=\T .
 \end{cases}
\]
When $p>0$, the rate
\[
             r_P(t)=tL_P'(t)-L_P(t)=\int J(tm)\dd P(m)
\]
increases strictly from zero to $s(P)$ as $t$ runs from zero to
infinity. In fact $J'(u)=u\ell''(u)>0$ for $u>0$, since
$\ell''(u)$ is the variance of $\Re z$ under the tilted law.
The tilted laws concentrate at $1$. On a finite group this gives
$J(u)\to\log q$. On the circle their relative entropy tends to
infinity, as seen by projecting to membership in an arbitrarily
short arc around $1$. Use monotone convergence for $r_P$.

Differentiating in \eqref{eq:C} yields
\begin{equation}\label{eq:range}
 C(P,h)=
 \begin{cases}
  0 & h=0,\\
  L_P'(t) & 0<h<s(P),\quad r_P(t)=h,\\
  \int m\dd P(m) & h\ge s(P).
 \end{cases}
\end{equation}
The endpoint values follow also from $\ell'(0)=0$ and
$\ell(u)/u\to1$ as $u\to\infty$. The formula shows that $C$ is
nondecreasing in $h$ and lies between zero and one. By
\eqref{eq:C} it is concave in $P$ and in $h$. For finite $h$,
\begin{equation}\label{eq:squeeze}
 C(P,r)\ge (r/h)C(P,h)\qquad(0<r<h).
\end{equation}
For $h=\infty$, taking $r$ large also approximates the answer
uniformly in $P$. Indeed $J(u)\le u$ for $u\ge0$, so
\[
 C(P,r)\ge L_P'(r),\qquad
 \sup_{0\le m\le1} m(1-\ell'(rm))\ \longrightarrow\ 0 .
\]
For later use, if $P$ varies weakly with fixed $h$, then $C(P,h)$
is continuous. In fact it is 1-Lipschitz for the Wasserstein distance
with cost $|m-m'|$, since $\ell(tm)/t$ is 1-Lipschitz in $m$.

\subsection{The value for a stationary source}

Write the ergodic decomposition of the law of $M$ as a mixture
over $\omega$ with mixing law $\pi$. Denote by $P_\omega$ the
one-coordinate distribution of $M_0$ in that component.
These components also index the ergodic decomposition of $\nu$.
Indeed a Bernoulli shift is mixing, so its product with an ergodic
component is ergodic. Its image under \eqref{eq:source} is still
ergodic and $M$ can be read from $|A|$. Define
\begin{equation}\label{eq:value}
                  V(\nu,h)=\int C(P_\omega,h)\dd\pi(\omega).
\end{equation}
For example, if a fair coin chooses between two constant amplitude
processes, zero and one, the answer is half of the value at amplitude
one. The same entropy allowance is available in each component.

\begin{thm}\label{thm:general}
Suppose $a$ is generic for \eqref{eq:source}. For every system
$(X,T)$ of entropy $h$, the supremum in \eqref{eq:binary}, for
either average, equals $V(\nu,h)$. More precisely,
\begin{enumerate}
\item The value is an upper bound for every choice of observable,
cuts and points. For any fixed observable there is a strict gap,
uniform over all cuts and points in the limiting bound, if
\begin{equation}\label{eq:strict}
                 \pi\{\omega:0<h<s(P_\omega)\}>0.
\end{equation}
\item There is a sequence of observables $f_l\in C(X,\D)$ depending
only on $(X,T)$ and $G$ with the following property. Given
$\eps>0$ and the stationary law of $M$, each sufficiently large
$l$ gives an observable $f_l$ for which the conclusions below hold.
The required $l$ may depend on the law. For each generic $a$
there is a nondecreasing $g(n)\to\infty$ depending only on $a$.
For any cuts as in \eqref{eq:pieces} with $|I_j|\le g(b_j)$
eventually, one can choose points so that $Q_0$ has a common limit
at least $V(\nu,h)-\eps$ in \eqref{eq:ces} and \eqref{eq:har}.
One can also achieve a common limit at least this large for $Q$,
possibly using different points.
\item For signs one can take real $f_l$. For these observables,
and also in the circle case, one can use the same points for both
scores, with all four limits equal.
\end{enumerate}
\end{thm}

In general the required $l$ must depend on the law.
Section~\ref{sec:unknown} computes the loss if one observable
is chosen in advance. Our proof uses Theorem~\ref{thm:dictionary}
to obtain a lower bound that works on all finite amplitude blocks
at once.

%% file: moving.tex
\section{Choosing where to restart}\label{sec:moving}

This section applies to any invariant probability $\nu$ on
$\D^\Z$ and any generic $a$ for it. Write $\Gamma(\nu,X)$ for
the invariant probabilities on $\D^\Z\times X$ under $S\times T$
with first marginal $\nu$. The second marginal is free. For the
absolute score, allow one additional coordinate $\theta\in\T$
with the identity transformation. Write $\Gamma^*(\nu,X)$ for
the corresponding set. Define
\begin{align}
 F_f(\nu)&=\max_{\zeta\in\Gamma(\nu,X)}
              \int\Re(z_0\ov{f(x)})\dd\zeta(z,x),\nonumber\\
 F_f^*(\nu)&=\max_{\zeta\in\Gamma^*(\nu,X)}
              \int\Re(\theta z_0\ov{f(x)})\dd\zeta(z,x,\theta).
                                                        \label{eq:join}
\end{align}
Both sets are nonempty and compact. The fixed coordinate $\theta$
represents one choice of direction for a whole piece. It may depend
on the ergodic component of the coupling.

\begin{prop}\label{prop:moving}
For every choice in \eqref{eq:pieces}, the limiting upper scores
of $Q_0$ and $Q$ are bounded respectively by $F_f(\nu)$ and
$F_f^*(\nu)$, in both \eqref{eq:ces} and \eqref{eq:har}.
There exists a single nondecreasing $g(n)\to\infty$ depending only
on $a$ such that, whenever $|I_j|\le g(b_j)$ eventually, each
of the two bounds is a limit for some choice of the points,
simultaneously for both averages. If the two bounds agree, one
choice of points works for both scores.
\end{prop}

For an integer $k\ge1$ let
\[
 \Psi_k(z)=\max_{x\in X}\Re\sum_{i=0}^{k-1}z_i\ov{f(T^i x)},\qquad
 \Psi_k^*(z)=\max_{x\in X}\abs{\sum_{i=0}^{k-1}z_i\ov{f(T^i x)}} .
\]
Both functions are continuous. Each divided by $k$ is
1-Lipschitz in $z$ for the mean distance on the $k$ coordinates.
We have
\begin{equation}\label{eq:joinlimit}
 \lim_{k\to\infty}\int\Psi_k/k\dd\nu=F_f(\nu),\qquad
 \lim_{k\to\infty}\int\Psi_k^*/k\dd\nu=F_f^*(\nu).
\end{equation}
Invariance gives the lower bounds for each $k$. For the upper
bounds take $z$ with law $\nu$ and choose $x$, and in the second
case $\theta$ too, within $1/k$ of the maximum of the sum.
Measurability follows by using the first suitable point of a
countable dense set. Average the joint law over the first $k$
iterates. A weak limit along any subsequence giving the upper
limit is invariant, since there are only two boundary terms
in testing invariance. Its first marginal is $\nu$ and its
integral in \eqref{eq:join} is the desired upper limit.

\subsection{An upper estimate for any cuts}

We will repeatedly use that if the ordinary means $A(v)$ of
a bounded sequence $u$ converge, then the harmonic means in
\eqref{eq:har} have the same limit. For $r=\lfloor U\rfloor$,
$v=\lfloor V\rfloor$, partial summation gives
\begin{equation}\label{eq:abel}
 \sum_{r<n\le v}\frac{u(n)}n
     = A(v)-A(r)+\sum_{r<n\le v}\frac{A(n-1)}n .
\end{equation}
The first two terms are bounded and any fixed initial part
contributes bounded mass. In particular a set of natural density
zero has vanishing relative weight in all these windows.

Choose a maximizing orientation on each $J\cap I_j$, writing it
as $\theta_j$. Use $\theta_j=1$ for $Q_0$. Extend $a$ arbitrarily
to a bilateral sequence $z$ with $z_0=a(1)$, and form the
probability
\[
   \frac1W\sum_j\sum_{n\in J\cap I_j} w_n\,
         \delta_{(S^{n-1}z,\,T^{n-b_j}x_j,\,\theta_j)}.
\]
Its integral in \eqref{eq:join} gives the score. Its first
marginal converges to $\nu$ by genericity and \eqref{eq:abel}.
Every limit is invariant. Indeed, except at cuts, going one
step forward simply advances the summation index. The endpoints
and the sum of the absolute successive weight differences together
cost $O(1/W)$ on bounded tests. The sites just before cuts have
density zero by \eqref{eq:pieces}, hence vanishing relative
weight in either average. This proves both upper bounds.

\subsection{A choice of cuts independent of the system}

The issue for the lower bound is that genericity counts
\emph{all} starts. We need a lower estimate for blocks starting
at a particular sparse set. Use a second scale longer than the
pieces.

Choose a nondecreasing integer sequence $L=L(N)\to\infty$ with
$L=o(N)$ such that the empirical law of $L$-words starting at
$1,\ldots,N$ has Wasserstein distance $o(1)$ from the $L$-word
marginal of $\nu$, for the mean coordinate distance. This is
possible by a diagonal choice, since for each fixed length the
alphabet is compact and the empirical laws converge weakly.
Take $g(n)=\lfloor\sqrt{L(n)}\rfloor$. For any allowed cuts
the largest length $D_N$ of a piece starting at or before $N$
is $o(L)$, including the possible last incomplete piece.

On each $I_j$ select $x_j$ maximizing the real sum on the entire
piece. Put $u(n)=\Re(a(n)\ov{f(T^{n-b_j}x_j)})$ there.
Take a window of length $L$ contained in $[1,N]$. Each complete
piece in it does at least as well as the restriction to this
piece of the single orbit maximizing the whole window. We can
restart at the corresponding point of that orbit. The two end
pieces together cost at most $4D_N$ in the comparison. Averaging
over windows gives
\begin{equation}\label{eq:lowerwindow}
 \frac1N\sum_{n\le N}u(n)\ge
 \frac1N\sum_{n\le N}\frac{\Psi_L(a_{n:})}{L}
           -\frac{4D_N}{L}-O(L/N).
\end{equation}
Indeed, all but at most $2L$ sites are counted $L$ times,
and the last at most $L$ starts may be added with the displayed
error after normalization. The mean of $\Psi_L/L$ differs from
its integral by $o(1)$ by our choice of $L$. The Lipschitz
constant used here is independent of $(X,T)$ and $f$.
This proves convergence to $F_f(\nu)$, also for harmonic weights
by \eqref{eq:abel}.

For $Q$ maximize on each entire piece over both $x_j$ and a phase
$\theta_j$. Use the real part of the oriented contribution as
$u(n)$. In \eqref{eq:lowerwindow} one may now use $\Psi_L^*$,
since on every complete piece one can also copy the phase
maximizing the window. The oriented score is a lower bound for
$Q$ on every $J$, including intersections that truncate a piece.
This proves the second convergence. When $F_f=F_f^*$ the first
choice already works by $Q_0\le Q$. This proves
Proposition~\ref{prop:moving}.

\begin{lem}\label{lem:real}
For the source \eqref{eq:source}, $F_f=F_f^*$ if $G=\T$, or if
$G=\{-1,1\}$ and $f$ is real.
\end{lem}
\begin{proof}
For real signs and real $f$ the orientation can be restricted to
$\pm1$ by \eqref{eq:joinlimit}. Thus in both cases we may take
the orientation in $G$. Decompose a maximizing coupling into
ergodic components. In almost every component the orientation is
constant and the first marginal is an ergodic component of $\nu$,
by uniqueness of ergodic decomposition. Each such marginal is
invariant under multiplication by any element of $G$, since the
phases are Haar independently of the amplitudes. Thus replacing
$z$ by $\theta z$ in the coupling preserves the first marginal
and absorbs the orientation. Taking $\theta=1$ gives the reverse
inequality.
\end{proof}

%% file: information.tex
\section{Why a fixed observable misses the interior}\label{sec:information}

We prove the upper and strict parts of Theorem~\ref{thm:general}.
The compactness in \eqref{eq:join} will allow us to work with
exact equality. The important feature of the entropy estimate
below is that its conclusion holds at \emph{every} finite block
length.

Take a coupling maximizing $F_f^*(\nu)$, and decompose it into
ergodic components. In almost every component the orientation is
constant. The source projection is ergodic and, by uniqueness of
ergodic decomposition, has one of the laws in \eqref{eq:source}
with the amplitudes in component $\omega$. Work in such a component
and write
\[
 P=P_\omega,\quad B_i=\ov\theta f(T^i x),\quad
 \alpha=\E\Re(A_0\ov{B_0}).
\]
For $M_i>0$ read $\xi_i=A_i/M_i$. Supply fresh independent Haar
variables at zeros, independent of the coupling. This gives the
phase marginal specified in \eqref{eq:source}. Superscript $k$
will indicate the block of coordinates $0,\ldots,k-1$.

\begin{lem}\label{lem:info}
For every $k\ge1$,
\[
 \II(\xi^k;B^k\mid M^k)
   =\E\,\KL\big(\cL(\xi^k\mid B^k,M^k)\,\Vert\, U_k\big)
       \le k h .
\]
Here $\II$ denotes conditional mutual information and $\KL$
relative entropy, with natural logarithms.
\end{lem}

\begin{proof}
Quantize $\xi$ and $B$ by finite Borel partitions, fixed over
time, obtaining $Y$ and $V$. By independence in the source law,
\[
 \II(Y^k;V^k\mid M^k)
    = k\HH(Y_0)-\HH(Y^k\mid V^k,M^k),
\]
where $\HH$ denotes Shannon entropy. The second term on the
right before subtraction is subadditive in $k$, by the chain
rule and the fact that conditioning decreases entropy. Therefore
for each integer $j\ge1$,
\[
 j\,\II(Y^k;V^k\mid M^k)\le
       \II(Y^{jk};V^{jk}\mid M^{jk})\le \HH(V^{jk}).
\]
The entropy rate of $V$ is at most $h$ by the variational
principle, since $V$ comes from a finite measurable partition of
$X$ and the orientation is fixed. Divide by $j$ and take
$j\to\infty$.

Refine both quantizations along sequences generating their Borel
fields. For fixed $Y$, the conditional entropy of $Y^k$ converges
by martingale convergence as the quantization of $B$ is refined.
Now refine $Y$. Relative entropy on increasing generating finite
partitions increases to relative entropy, and one can integrate
by monotone convergence. The reference law is $U_k$ since $\xi^k$
is independent of $M^k$. This proves the claim.
\end{proof}

\subsection{The two possible losses}

For $u\ge0$ and $b\in\D$, put
\[
       \ell_b(u)=\log\int_G e^{u\Re(z\ov b)}\dd U_G(z).
\]
Then
\begin{equation}\label{eq:aligned}
 \ell_b(u)\le\ell(u),\quad
 \text{with equality for $u>0$ precisely when $b\in G$.}
\end{equation}
To see this, for $v>0$ expand
\[
 e^{v\Re z}=\sum_{j,l\ge0}\frac{(v/2)^{j+l}}{j!\,l!}z^{j-l}
                    \qquad (z\in\T).
\]
Every integer Fourier coefficient is strictly positive. At
$v=u|b|$ the integral over $\T$ keeps only the constant coefficient.
On the $q$th roots the integral keeps the multiples of $q$.
Rotating by $\arg b$ maximizes this last sum precisely when
$e^{iq\arg b}=1$, by the coefficient at $q$. Strict increase in
the aligned radius gives \eqref{eq:aligned}, including $b=0$.

For $h<\infty$ and $t>0$, define a probability $Q_t$ on $G^k$,
depending on $M^k,B^k$, with density relative to $U_k$ equal to
\[
 \prod_{i=0}^{k-1}
        \exp\big(t M_i\Re(z_i\ov{B_i})-\ell_{B_i}(tM_i)\big).
\]
Changing the reference density in Lemma~\ref{lem:info} gives
\begin{align}
 k\big(h-t\alpha+L_P(t)\big)
 &\ge \E\,\KL\big(\cL(\xi^k\mid B^k,M^k)\,\Vert\,Q_t\big)
                                                        \notag\\
 &\hspace{8mm}+ k\,\E\big(\ell(tM_0)-\ell_{B_0}(tM_0)\big).
                                                       \label{eq:gaps}
\end{align}
Both terms are nonnegative. Thus $\alpha\le C(P,h)$. This bound
also holds at infinite entropy since $|A_i|=M_i$.

\subsection{Equality would force fresh randomness at every active site}

Suppose $0<h<s(P)$ and $\alpha=C(P,h)$. Choose $t$ as in
\eqref{eq:range}. For every $k$ both terms in \eqref{eq:gaps}
vanish. Consequently $B_i\in G$ whenever $M_i>0$, almost surely,
and the conditional phase law is the product $Q_t$.

Given $M^k$, let $E$ be the set of indices with positive amplitude.
On the event of each fixed such set take characters $\chi_i$ of
$G$, $i\in E$, at least one nontrivial. Conditional independence
in the source and then the formula for $Q_t$ give
\[
 0=\E\left(\prod_{i\in E}\chi_i(\xi_i)\,\middle|\, M^k\right)
   =\left(\prod_{i\in E} c_{\chi_i}(tM_i)\right)
       \E\left(\prod_{i\in E}\chi_i(B_i)\,\middle|\,M^k\right)
\]
with
\[
 c_\chi(v)=\int_G\chi(z)e^{v\Re z-\ell(v)}\dd U_G(z)>0
                   \qquad(v>0).
\]
The positivity follows from the same series as
\eqref{eq:aligned}. Hence the conditional law of $(B_i)_{i\in E}$
is Haar product, by uniqueness of Fourier coefficients. The
characters form a countable family, so this holds simultaneously
for all the characters under consideration.

Partition $G$ into $l$ sets of equal Haar mass, taking $l=q$ in
the finite case and any $l\ge2$ on the circle. Extend this to a
partition of $\D$. The resulting observation of $B^k$ has entropy
at least its conditional entropy given $M^k$, which is at least
$kp\log l$ by restriction to the active coordinates. Its entropy
rate would be at least $p\log l$, contradicting the bound by $h$
for a suitable $l$.

Integrating over the components of the maximizing coupling proves
$F_f^*(\nu)\le V(\nu,h)$ and gives strict inequality under
\eqref{eq:strict}. This proves the desired assertions by
Proposition~\ref{prop:moving}.

%% file: interior.tex
\section{A finite dictionary across the whole entropy curve}\label{sec:interior}

We have an upper bound in terms of entropy and a construction in
terms of an upper fraction of the scores. To pass between the two
we need a finite estimate. The logarithmic correction has a simple
form if made \emph{before} optimization. It is then valid all the
way through saturation, even if the optimizing parameter tends
to infinity.

Given $m\in[0,1]^H$ write $P_m=H^{-1}\sum_i\delta_{m_i}$. Put
\begin{equation}\label{eq:center}
 \psi(t)=\sum_i\ell(tm_i),\qquad
 R=\left(\log K-\tfrac12\log H\right)_+,\qquad
 b_H=H C(P_m,R/H)=\inf_{t>0}\frac{R+\psi(t)}t.
\end{equation}
The score of a word $w\in\D^H$ against independent Haar phases
$X_i$ is $\sum_i m_i\Re(X_i\ov{w_i})$.

\begin{thm}\label{prop:interior}
Fix $h_0>0$. Uniformly in $G,m$ and $K\ge e^{h_0H}$,
\begin{equation}\label{eq:interior}
                 T_K(m)=b_H+O_{h_0}(1).
\end{equation}
The best expected score over lists of $K$ words in the disk is
also $b_H+O_{h_0}(1)$. On the lists in
Theorem~\ref{thm:dictionary}, the maximum score $S$ and the score
$S$ from the balanced selection of that theorem both satisfy
\begin{equation}\label{eq:two-tails}
                  \Pp(|S-b_H|>v)\le C e^{-cv},\qquad v\ge0 ,
\end{equation}
with constants depending only on $h_0$. The upper tail bound holds
for an arbitrary list of words in the disk.
\end{thm}

For instance, for a binary support of size $m$ and signs, the
center is $m I^{-1}(\min\{R/m,\log2\})$ when $m>0$.
The error in \eqref{eq:interior} is bounded in total score even
when $m$ passes through $\log_2 K$. For a fixed rate strictly
inside the curve, subtracting $\tfrac12\log H$ from the budget
subtracts $\tfrac1{2t}\log H$ from the score to leading order,
where $t$ is the optimizing parameter before the correction.
We give the calculation for the M\"obius support in
Section~\ref{sec:threshold}.

\subsection{A strip of bounded width after a tilt}

Let $Y$ be any of the word scores, and $\phi(t)=\log\E e^{tY}$.
Under the law of density $e^{tY-\phi(t)}$, denoted by a subscript
$t$, the summands remain independent with total mean $\phi'(t)$
and total variance $\phi''(t)$. Two elementary estimates will be
used. First, for $0\le u\le t$,
\begin{equation}\label{eq:var}
  e^{-2(t-u)}\phi''(t)\le\phi''(u)\le e^{2(t-u)}\phi''(t).
\end{equation}
Indeed each summand lies in $[-1,1]$, so its density ratio between
the two tilts lies between the indicated factors. Minimize the
mean squared distance to a constant for each summand and sum.

Second, writing $V=\phi''(t)$, for some absolute $B,c_1>0$ we have
\begin{equation}\label{eq:strip}
 \sup_y\Pp_t\{y\le Y\le y+1\}\ll V^{-1/2},\qquad
 \Pp_t\{|Y-\phi'(t)|\le B\}\ge c_1 H^{-1/2}.
\end{equation}
The first bound is vacuous if $V=0$. For $V>0$ the sum of third
absolute centered moments is at most $2V$. Thus the Berry--Esseen
inequality for independent summands \cite[Theorem 13]{KV} bounds
the difference between the tilted distribution function and
the matching normal distribution function by $O(V^{-1/2})$.
This gives the first assertion. For the second, take $B$ so large
that, when $V\ge B^2$, the normal mass of the centered interval
of radius $B$ exceeds twice the distribution function error by
at least $c_1 V^{-1/2}$. This uses the lower bound on the normal
density within one standard deviation. Since $V\le H$ this
suffices. For $V<B^2$ take the radius $2B$ and use Chebyshev's
inequality. Rename the larger radius $B$.

\subsection{Moving the tilt to get the lower bound}

\begin{proof}[Proof of Theorem~\ref{prop:interior}]
We may assume $R\ge h_0H/2$ since bounded lengths can be absorbed
by increasing the constants. Use first the all-one word, so
$\phi=\psi$, and put $r(t)=t\psi'(t)-\psi(t)$. Choose a constant
$D>B$ with $c_1e^D\ge1$. Take $s$ such that
\begin{equation}\label{eq:slack}
                     r(s)+D(1+s)=R .
\end{equation}
For large $H$ this has a unique positive solution, even when
the entropy budget permits saturation. It is bounded away from
zero in terms of $h_0$, since $r(s)=\int_0^s u\psi''(u)\dd u
\le Hs^2/2$. By \eqref{eq:strip} the interval of radius $B$
about $\psi'(s)$ has probability in the original law at least
\[
       c_1 H^{-1/2}e^{-r(s)-sB}\ge 1/K.
\]
On the other hand $b_H\le (R+\psi(s))/s=\psi'(s)+D(1+1/s)$.
Thus the entire upper fraction law is supported on
$[b_H-O_{h_0}(1),\infty)$. This proves the lower bound in
\eqref{eq:interior} and gives the lower tails in
\eqref{eq:two-tails} by \eqref{eq:exp-score} and the comparison
of the selected score with the maximum.

\subsect{An upper bound allowing arbitrary words}
If $b_H=\sum_i m_i$ the upper tail is zero. Otherwise take $t>0$
with $r(t)=R$ by \eqref{eq:range}. We have $t\ge\sqrt{h_0}$.
Consider any word in the disk with log moment generating function
$\phi$. By \eqref{eq:aligned}, $\phi(t)\le\psi(t)$. Moreover
\begin{equation}\label{eq:laplace-gap}
            \psi(t)\ge e^{-2t}R,\qquad
            \phi''(t)\ge 2e^{-2t}\phi(t)/t^2.
\end{equation}
For the first inequality, integrate $\psi''(u)$ against $t-u$,
and compare with its integral against $u$ on $[0,t]$. The two
weights have equal integrals and the variances differ by factors
at most $e^{2t}$ by \eqref{eq:var}. For the second, integrate
$\phi''(u)$ against $t-u$ and compare with its value at $t$.
Both scores have mean zero before tilting.

We claim that for all real $y$,
\[
                \Pp\{Y\ge y\}\ll_{h_0}
                         H^{-1/2} e^{3t+\psi(t)-ty}.
\]
If $\phi(t)<\psi(t)/2$, exponential Markov gives the claim since
$e^{-\psi(t)/2}\ll 1/\sqrt{\psi(t)}\ll_{h_0}e^t/\sqrt H$.
Otherwise \eqref{eq:laplace-gap} gives
$\phi''(t)\gg_{h_0} H e^{-4t}/t^2$.
Use \eqref{eq:strip} on successive unit intervals above $y$ and
change back to the original law. The weights decrease geometrically
with ratio $e^{-t}$, and the interval bound is
$O_{h_0}(t e^{2t}/\sqrt H)$. This proves the claim.

Finally $K H^{-1/2}e^{\psi(t)-t b_H}=1$. At $y=b_H+v$,
multiplying the tail bound by $K$ therefore gives
$O_{h_0}(e^{-t(v-3)})$. This suffices for $v\ge3$ since $t$ is
bounded away from zero. Use the trivial bound for $v<3$.
Multiplication by $K$ handles both the union over the list and
the upper fraction of the all-one score distribution.
Integrating the tails completes the proof.
\end{proof}

%% file: realization.tex
\section{Reading balanced indices in a Bernoulli factor}\label{sec:realization}

We now construct the sequence of observables in
Theorem~\ref{thm:general}. The desired coupling has one prescribed
source marginal. We shall also prescribe the marginal on $X$, using the same one for every source with the given phase group.

\subsection{A supply of independent labels}

If $h=0$, both bounds are zero by Section~\ref{sec:information}
and one takes $f=0$ throughout. For $h>0$, fix finite rates
\begin{equation}\label{eq:rates}
                        0<r<R<s<h .
\end{equation}
Take $r$ close enough to $h$, or large enough if $h=\infty$,
so that $C(P,r)\ge C(P,h)-\eta$ for all $P$.
The variational principle and ergodic decomposition
\cite[Chapter 8]{Walters} give an ergodic invariant probability
$\kappa$ on $X$ with metric entropy greater than $s$.
Pass to its natural extension $(\widehat X,\widehat T,\widehat\kappa)$,
using the shift of trajectories $(x_i)_{i\in\Z}$ with
$T x_i=x_{i+1}$. It is ergodic with the same entropy.
Indeed, finite-coordinate partitions can be approximated by
partitions read from a single sufficiently early coordinate,
and such partitions and their time translates generate the
extension. The same approximation reduces ergodicity to that
of $\kappa$ by the mean ergodic theorem.

Choose a finite alphabet law of entropy $s$, possible by continuity
on a sufficiently large simplex. By Sinai's factor theorem
\cite{Sinai,Seward}, the extension admits a Bernoulli factor
consisting of two independent sequences
\begin{itemize}
 \item independent letters with this alphabet law,
 \item independent markers of probability $\tau>0$ per site.
\end{itemize}
Here $\tau$ can be arbitrarily small. The sum of the two entropies
must be below the entropy of $\kappa$. The extension is a standard
probability system and its action is free almost surely, since an
ergodic action with periodic points of positive measure would have
entropy zero.

Take $H$ large and $K=\lfloor e^{HR}\rfloor$. We need a
rule to read a uniform index in $\{1,\ldots,K\}$ from a block of
$H$ letters. We can allow occasional failures. Words with a fixed
vector of letter counts are equiprobable. Within each such class
split the words into groups of size $K$, assigning a distinct
index to each member of a group. Declare failure on the leftover
words. Conditional on success the index is exactly uniform.
The probability $e_H$ of failure tends to zero. In fact the
number of leftovers is at most $(H+1)^b K$ for alphabet size $b$.
The total mass of words of probability exceeding
$e^{-H(s+R)/2}$ tends to zero by the law of large numbers for
the negative log probabilities. The remaining leftovers have
total mass at most $(H+1)^b K e^{-H(s+R)/2}$.

Starting at each marker, lay down successive complete $H$-blocks
up to but excluding the next marker, leaving fewer than $H$ sites.
The probability of an uncovered site is at most $H\tau$ since such
a site precedes a marker by fewer than $H$ places. The rule is
defined on a shift-invariant set of full probability. Use the list
from Theorem~\ref{thm:dictionary} for the fixed group $G$.
The decoder on the factor reads, at the origin, the corresponding
position of the word indexed by its block. Give it value zero on
a failure or an uncovered site. This is a measurable function of
the factor alone. It is real for signs.

\subsection{Coupling the factor to the source}

We specify how to draw the factor jointly with \eqref{eq:source}.
Draw the markers independently of the source. Declare failure
independently on each complete block with probability $e_H$.
For a successful block with amplitude vector $m$, apply the
balanced rule of Section~\ref{sec:transport} to its phases.
Since $\log K-\tfrac12\log H\ge Hr$ for large $H$,
Theorem~\ref{prop:interior} with $h_0=r$, monotonicity of $C$ and
the integrated tail bound give conditional expected score per
letter on that block at least
\begin{equation}\label{eq:success}
                         C(P_m,r)-\eta .
\end{equation}
Conditional on the entire amplitude process, the markers and the
failure flags, the successful indices are independent and uniform.
Indeed the phases on disjoint blocks are independent, and the
auxiliary randomizations are taken independently. This is the
point at which balancing the index is needed.

In each successful block, now draw the alphabet word from its
original product distribution conditional on giving the chosen
index. In a failed block condition on failure, and at uncovered
sites draw ordinary independent letters. All draws use independent
auxiliary randomness. Integrating the indices and then the failure
flags shows that, conditional on the markers, the letters have
exactly their original product distribution. Every rule commutes
in law with translation. Hence we have a stationary coupling with
the required Bernoulli factor.

Write $b$ for the value of the decoder at the origin and $\vartheta$
for the probability of coverage. By stationarity the contribution
at the origin from successful blocks equals the probability that
a successful block starts there times its expected total score.
To see this, sum over the $H$ possible offsets of the origin and
shift each term back to the start. The probability of such a start
is $\vartheta(1-e_H)/H$. The choice of blocks and their successes
is independent of $M$. Thus
\[
 \E\Re(A_0\ov b)\ \ge\
   \vartheta(1-e_H)\big(\E\, C(P_{M^H},r)-\eta\big).
\]
Define the continuous function of the source law
\begin{equation}\label{eq:finitevalue}
                 V_H(\nu)=\E\,C(P_{M^H},h).
\end{equation}
Continuity follows since $M_i=|A_i|$ and $C$ is continuous in
its first argument. For all sufficiently large $H$ choose
$\tau$ sufficiently small that $e_H,H\tau\le\eta$. By the
choice of $r$ the correlation is at least $V_H(\nu)-4\eta$.

\subsection{Returning to a continuous observable}

Lift the coupling to the natural extension by drawing the point
there conditionally on the factor, independently of the source
given the factor. Invariance follows from the almost sure
equivariance of the conditional laws, by uniqueness of
disintegration for invertible systems. The lifted decoder depends
only on the extension coordinate. Its marginal law on that
coordinate is always $\widehat\kappa$.

Approximate the lifted decoder in $L^1(\widehat\kappa)$ to error
$\eta$ by a continuous function of finitely many coordinates.
This follows from regularity and Stone--Weierstrass. Take the
approximating function continuous on the ambient finite product
of copies of $X$, and project its values onto the closed unit
disk, or onto $[-1,1]$ for signs. Because later coordinates are
iterates of earlier ones, on trajectories the approximation has
the form $f(x_{-d})$ for some $d\ge0$ and $f\in C(X,\D)$.
Projecting the coupling to $(A,x_{-d})$ gives an element of
$\Gamma(\nu,X)$, even when $T$ is not invertible. The error in
the expected score is at most $\eta$.

We have proved that for each $\eta>0$ and each sufficiently
large $H$ there exists an observable $f$ depending only on the
system, $G$, $\eta$ and $H$ with
\begin{equation}\label{eq:uniformfinite}
 V_H(\nu)-5\eta\le F_f(\nu)\le F_f^*(\nu)\le V(\nu,h)
\end{equation}
for all the source laws under consideration.

On a component $\omega$ the expected empirical amplitude
distribution is $P_\omega$. Concavity therefore gives
$V_H(\nu)\le V(\nu,h)$. For convergence in the other direction
we use the ergodic theorem. The measures $P_{M^H}$ converge weakly almost
surely to $P_\omega$ in that component. Continuity and bounded
convergence give $V_H(\nu)\to V(\nu,h)$ for each law separately.
Choose $\eta_l\downarrow0$ and $H_l\to\infty$ sufficiently large
for \eqref{eq:uniformfinite} at $\eta_l$. The observables obtained
there satisfy the conclusion by Proposition~\ref{prop:moving}
and Lemma~\ref{lem:real}. This proves
Theorem~\ref{thm:general}.

%% file: unknown.tex
\section{The cost of choosing an observable in advance}\label{sec:unknown}

The same list worked at a fixed length for all amplitude vectors.
Why should the assertion about a stationary process require a length
depending on its law? A mask can stay constant for a very long time
and still be mixing. This gives a sharp obstruction.

Fix $(X,T)$ and $G$. We identify stationary amplitude laws with
their source laws \eqref{eq:source}. This is a homeomorphism onto
a compact set in the weak topology, by taking absolute values in
one direction and integrating finite-block tests over independent
phases in the other. Write $V(\nu)=V(\nu,h)$ in this section and
put $c=C(\delta_1,h)$. In every result of this section one may use
$F_f^*$ in place of $F_f$, and one may restrict $f$ to real values
for signs.

\begin{thm}\label{thm:prior}
Fix a one-site amplitude law $P$ and let
$\rho=\int m\dd P(m)$. For the family $\cA_P$ of all stationary
processes with that amplitude marginal,
\begin{equation}\label{eq:regret}
   \inf_f\sup_{\nu\in\cA_P}\big(V(\nu)-F_f(\nu)\big)
                          = C(P,h)-\rho c .
\end{equation}
The result is unchanged if the family is restricted to mixing
processes. If the marginal too is free and $0<h<s(\delta_1)$,
the corresponding value is $h/t_c$, where $t_c$ is the unique
positive solution of $\ell(t_c)/t_c=c$. The value is zero for
$h=0$ or $h\ge s(\delta_1)$. For $h>0$ the best relative guarantee is
\begin{equation}\label{eq:relative}
      \sup_f\inf_{\nu:\,V(\nu)>0}\frac{F_f(\nu)}{V(\nu)}=c.
\end{equation}
\end{thm}

\begin{proof}
Take a coupling for amplitude constantly one giving a real score
within $\eps$ of $c$, using Theorem~\ref{thm:general} and
\eqref{eq:uniformfinite}. Multiply the phases by an independent
copy of the required stationary amplitudes. This gives the same
observable and a score at least $\rho(c-\eps)$. By concavity,
$V(\nu)\le C(P,h)\le\rho$. This proves the upper bound for the
loss and the lower bound for \eqref{eq:relative}.

For fixed $f$, $F_f$ and $F_f^*$ are upper semicontinuous in $\nu$:
a weak limit of maximizing couplings is admissible for the limiting
law. Now renew the amplitude independently from $P$ with probability
$\delta$ at each step and keep it unchanged otherwise. Start in
stationarity. This process is mixing for $\delta>0$, since a
renewal separates past and future. Hence $V(\nu_\delta)=C(P,h)$.
As $\delta\downarrow0$ the finite blocks converge in law to a
single amplitude, drawn from $P$ and kept forever. Its value is
$\int C(\delta_m,h)\dd P(m)=\rho c$ by homogeneity.
Upper semicontinuity gives the reverse inequality in
\eqref{eq:regret} for every fixed $f$.

For the relative guarantee use the same construction with
$P=(1-\rho)\delta_0+\rho\delta_1$. Then
$C(P,h)=\rho C(\delta_1,h/\rho)$. First let $\delta\downarrow0$
and then $\rho\downarrow0$ to give the upper bound $c$.

The observable in the first paragraph works simultaneously for
all $P$. Thus for free marginal it remains to maximize
$C(P,h)-\rho c$. The cases $c=0$ and $c=1$ follow at once.
In the interior, $\ell(t)/t$ increases strictly from zero to one.
At $t_c$ convexity gives $\ell(t_c m)\le m\ell(t_c)$ for
$0\le m\le1$. Consequently $C(P,h)-\rho c\le h/t_c$. To attain
this bound write $J(t_0)=h$. Then
$\ell'(t_0)=c>\ell(t_0)/t_0$, so $t_c>t_0$.
Take binary amplitudes of density $\rho_*=h/J(t_c)\in(0,1)$.
For this law $t_c$ minimizes \eqref{eq:C} and all the inequalities
in the estimate are equalities.
\end{proof}

For signs, the worst additive loss over all laws already occurs
as a supremum over periodic binary masks with a uniformly chosen
starting residue. Take longer and longer periods $L$, using a
single run of $\lfloor\rho_* L\rfloor$ ones followed by zeros.
Each law is ergodic and converges to the mixture of two constant
masks used above. These sources have arithmetic realizations:
multiply $\lambda(n)$ by the periodic mask, and use
\eqref{eq:affine} below with the corresponding residue tests.

\subsection{Which families admit uniform approximation?}

Let $\cA$ be a nonempty family of source laws, with any metric
$d_*$ for weak convergence. Define its upper envelope on the
closure by
\[
  V^+_{\cA}(\nu)=\lim_{\delta\downarrow0}\sup\{V(\nu'):
        \nu'\in\cA,\ d_*(\nu,\nu')<\delta\}.
\]

\begin{prop}\label{prop:compact}
For every such family,
\[
 \inf_f\sup_{\nu\in\cA}\big(V(\nu)-F_f(\nu)\big)
          =\max_{\nu\in\ov{\cA}}\big(V^+_{\cA}(\nu)-V(\nu)\big).
\]
On a compact family there is a common observable at every positive
accuracy if and only if $V$ is continuous on that family.
\end{prop}

\begin{proof}
For the lower bound approach a given law in the closure along a
sequence realizing its upper envelope and use upper semicontinuity
of $F_f$ and the bound $F_f\le V$. For the reverse bound,
$V_{2H}\ge V_H$ by splitting a word into halves and using
concavity in the empirical measure and stationarity. Hence $V$
is the increasing limit of the continuous functions $V_{2^j}$.
The upper semicontinuous functions $V^+_{\cA}-V_{2^j}$ decrease on
a compact space, so their maxima decrease to the maximum of their
limit. Indeed, take a convergent subsequence of maximizing points
and compare first at any fixed index. Apply \eqref{eq:uniformfinite}
at these lengths and let the error tend to zero. The final claim
follows since $V$ is lower semicontinuous.
\end{proof}

%% file: signs.tex
\section{From ordinary Chowla correlations to the source law}\label{sec:signs}

We identify the arithmetic input explicitly. For fixed positive
integers $a_j$ and integers $b_j$, $1\le j\le k$, $k\ge1$, with
$a_i b_j\ne a_j b_i$ for $i\ne j$, and any fixed periodic weight
$c$, we use
\begin{equation}\label{eq:affine}
       \lim_{N\to\infty}\frac1N\sum_{n=1}^N
           c(n)\prod_{j=1}^k\lambda(a_j n+b_j)=0 .
\end{equation}
Omit any terms with nonpositive arguments. This is the Liouville
case of Vojdanovski's Theorem~1 \cite{V}, in the paper at the
revision specified in the references. The prime sum estimate
there uses the Dirichlet case of \cite[Corollary 1.2]{OAI}.
The arguments below can equally be read as implications from
\eqref{eq:affine}. Neither the number of forms nor the periods in
that limit are allowed to vary with $N$.

\subsection{A support given by divisibility}

Let $\cB$ be an empty or countable set of pairwise coprime integers
$b>1$ with $\sum_{b\in\cB}1/b<\infty$. Write $m(n)$ for the
indicator that no $b\in\cB$ divides $n$. The stationary mask used
below is given by independent uniform residues $R_b\bmod b$,
\begin{equation}\label{eq:Bfree}
 M_i=\ind_{\{R_b+i\ne0\bmod b\ \text{for every } b\in\cB\}},
 \qquad \rho=\E M_i=\prod_{b\in\cB}(1-1/b)>0 .
\end{equation}
For the mask law in the infinite case see El Abdalaoui,
Lema\'nczyk and de la Rue \cite[Corollary 2.6 and Theorem 4.1]{ELR}.
For the passage from Chowla to the signed stationary law see
\cite[Remark 4.4 and Lemma 4.6]{EKLR1}. We give the argument
including the progression tests needed below.

Adding one to all residues is ergodic, since the action is
transitive on each finite collection by the Chinese remainder
theorem and finite-coordinate functions are dense in $L^2$.

\begin{prop}\label{prop:arith}
Fix an integer $d\ge1$ and a nonempty finite set $F$ of nonnegative integers.
Then
\begin{equation}\label{eq:masked}
          a(n)=m(n)\prod_{j\in F}\lambda(dn+j)
\end{equation}
is generic for \eqref{eq:source} with the mask \eqref{eq:Bfree}
and independent fair signs. All finite word frequencies of $a$
also exist along each fixed arithmetic progression of starts.
\end{prop}

\begin{proof}
For a finite collection of moduli, the mask in a block is a
periodic function of its start, with the law prescribed by the
residues when starts run over all integers. At each position the
cost in upper density of adding the remaining tests is bounded
by the tail of $\sum 1/b$. Indeed, up to $N+i$ there are at most
$(N+i)/b$ positive multiples of $b$. A fixed progression of starts
of modulus $L$ increases the bound on relative upper density by
at most a factor $L$. This proves existence of mask frequencies,
also on progressions.

Consider a nonempty set $E$ of positions in the block. In the
product of the corresponding signs the offsets $di+j$ occur for
$(i,j)\in E\times F$. Those of even multiplicity disappear and the
smallest survives, since the pair giving it is unique. We are
left with a nonempty set of forms of common slope $d$ and distinct
roots. By \eqref{eq:affine}, the product has zero limiting mean
with any prescribed finite mask tests and any progression test.
The same is true for the full mask by the tail bound. Expanding
the indicators of any specified signs on the active positions
gives the fair product law conditional on the mask.
\end{proof}

Take $d=1$ and $F=\{0\}$. The empty family gives $\lambda$ and
$\cB=\{p^2:p\text{ prime}\}$ gives $\mu$. For \eqref{eq:quartic}
take $d=3$, $F=\{0,1,2,3\}$ and the empty family. Indeed,
$\lambda(3n)\lambda(3n+3)=\lambda(n)\lambda(n+1)$.
Theorem~\ref{thm:general} now proves Theorem~\ref{thm:main} and
its extension to \eqref{eq:masked} with $\rho$ as in
\eqref{eq:Bfree}. Formula \eqref{eq:abel} gives the same limiting
word laws on all the harmonic windows.

\subsection{Two sequences with the same mean amplitude}

With $\varphi$ denoting Euler's totient, consider
\[
                          a(n)=\lambda(n)\varphi(n)/n .
\]
Use residues modulo the primes and take
$M_i=\prod_{p:\,R_p+i=0\bmod p}(1-1/p)$. The product is positive
almost surely because $\E\sum_{p:\,R_p+i=0\bmod p}1/p=\sum_p1/p^2$.
It is strictly less than one almost surely by independence and
$\sum_p1/p=\infty$. Truncation at $p\le y$ changes the arithmetic
amplitude by at most $\sum_{p>y,\ p\mid n}1/p$, with average at
most $\sum_{p>y}1/p^2$ on initial intervals. The same bound holds
in expectation for the stationary amplitude. Apply \eqref{eq:affine}
with periodic tests at each truncation and use uniform continuity
for continuous tests on each fixed block. This gives genericity
for \eqref{eq:source} with the indicated ergodic amplitude process.

Now $\E M_0=\prod_p(1-1/p^2)=6/\pi^2$, as for $|\mu|$.
Here the saturation rate is $\log2$ since there are no zeros.
For every $0<h<\log2$ the supremum for this sequence is strictly
smaller than that for $\mu$. In fact for $t>0$ strict convexity
gives $\E\log\cosh(tM_0)<(6/\pi^2)\log\cosh t$. Evaluate
\eqref{eq:C} at the minimizing $t$ for $\mu$ when
$h<(6/\pi^2)\log2$. Above or at that threshold use
\eqref{eq:range} for the new amplitude law.

\subsection{A circle-valued example from Liouville}

A single sequence with uniform phase marginal need not have the
independence in \eqref{eq:source}. Here is one where every finite
block has the required law. Set
\[
 R(n)=\sum_{l=1}^\infty 2^{-l}
       \frac{1-\lambda(2^l n+1)}{2},\qquad
 a(n)=m(n)e^{2\pi i R(n)} .
\]
For different pairs $(i,l)$ the forms $2^l(n+i)+1$ have distinct
roots, since $-i-2^{-l}$ determines both $i$ and $l$.
Thus any finite array of digits has the fair product law in
the limit, independently of the mask, by \eqref{eq:affine} and
the truncation argument above. The tail of the digit expansion
is uniformly small. This gives \eqref{eq:source} with $G=\T$.
Replacing $R(n)$ in the exponential by $\lfloor q R(n)\rfloor/q$
gives the law for the $q$th roots, since the discontinuities have
zero probability in every finite limiting block. In particular,
the finite groups occurring below have examples using only
\eqref{eq:affine}. In the circle case the convergence here is
weak. A maximum over a fixed finite list is a continuous score.
We use arbitrary measurable balanced rules only under the
stationary law, where they act on random phases.

%% file: single.tex
\section{Using one orbit}\label{sec:single}

Consider the arithmetic sequences \eqref{eq:masked}, with
$\rho$ as in \eqref{eq:Bfree}. A single orbit is always subject to
the upper bound in Theorem~\ref{thm:main}. Indeed its segments can
be read on any partition by choosing the points along that orbit.
If we must use a single orbit in \emph{every} prescribed system,
that bound need not be sharp. Each of our sequences is bounded and
has mean zero along every infinite arithmetic progression, by
Proposition~\ref{prop:arith}. The examples of
\cite[Theorem 3.1]{DS1} therefore apply. Here are three situations
in which one can nevertheless obtain the full value as a supremum.

\subsection{A system attaining saturation}

Fill each zero of $a$ with $+1$ and call the resulting binary
sequence $y$. The coordinate observable along this sequence gives
$a(n)y(n)=|a(n)|$, of mean $\rho$. Its one-sided shift orbit closure
has entropy exactly $\rho\log2$. For the upper estimate restrict
the divisibility tests to a finite set $\cB_0\subset\cB$ of
period $L=\prod_{b\in\cB_0}b$. For each of at most $L$ possible
alignments, all the negative signs in a length $H$ word must lie
in a set of size at most
\[
           H\prod_{b\in\cB_0}(1-1/b)+L .
\]
Count the binary choices there, take $H\to\infty$ and then
exhaust $\cB$. The matching lower bound follows from
\eqref{eq:binary}, since smaller entropy would give a strictly
smaller score.

\subsection{A prescribed entropy budget for Toeplitz sequences}

Call a bilateral binary sequence $y$ Toeplitz if every site is
periodic with a period that can depend on the site. Write $h(y)$
for the topological entropy of its shift orbit closure.
Constructions of Toeplitz sequences correlated with arithmetic
functions include \cite[Section 7]{EKLR1} and
\cite[Corollary 6.2 and Example 6.3]{DK}.
For approximation of arbitrary finite-alphabet sequences by
Toeplitz sequences with entropy control see
\cite[Theorem 1.1]{HLSY}. We will first choose a good list
and carry out the periodic assignments on the \emph{indices}.
This keeps the original upper bound on the number of choices
per block.

\begin{thm}\label{thm:toeplitz}
For $a$ in \eqref{eq:masked} and $h\ge0$, the supremum of
\[
                   \lim_{N\to\infty}
                       \frac1N\sum_{n\le N}a(n)y(n)
\]
over binary Toeplitz sequences $y$ with $h(y)\le h$ for which
the limit exists is $C_\rho(h)$. The selected sequences give the
same limits on all windows \eqref{eq:har}. For $h>0$ the
supremum is never attained, even with an upper limit in either
averaging scheme.
\end{thm}

\begin{proof}
The upper estimate follows by taking the coordinate observable.
At $h=0$ use a constant sequence. Suppose $h>0$.
Choose $0<r<R<h$. Take $K=\lfloor e^{RH}\rfloor$ and the list
from Theorem~\ref{thm:dictionary} for signs. Optimize the score
against each $H$-word of $a$ with a fixed tie rule. Averaged over
all starts in the limiting word law, the score per letter is at
least
\[
                     \E C(P_{M^H},r)-o(1)
\]
by Theorem~\ref{prop:interior}, since
$\log K-\tfrac12\log H\ge Hr$ for large $H$. This lower bound
tends to $C_\rho(r)$ by the ergodic theorem. Fix a sufficiently
large $H$. The mean score exists
on every residue class of starts modulo $H$ by
Proposition~\ref{prop:arith}. Choose one with at least the mean
over all starts. Reading consecutive blocks in that alignment
gives an index sequence $(u_i)_{i\ge0}$. Any initial incomplete
block is immaterial.

Extend $u$ arbitrarily to $\Z$. Enumerate $\Z$ and on reaching an
unassigned index $i$ prescribe $u_i$ at every site of $i+P_i\Z$.
Choose $P_i>2|i|+1$, a multiple of all previous periods, so large
that $\sum_i 1/P_i\le\eta$ over the chosen indices. This
progression misses all previous ones by divisibility. Every site
is eventually assigned, so the resulting index sequence is
Toeplitz. Concatenate its specified words of length $H$, keeping
the chosen alignment. Every output letter is periodic with a
period $H P_i$. Words of length $n$ have at most
$H K^{\lceil n/H\rceil+1}$ possible values, so $h(y)\le R$.

The first $N$ nonnegative indices differ from $u$ in at most
$2N\eta$ positions. Indeed each change is at a positive translate
$i+lP_i$ with $l\ge1$ and $i+lP_i\ge lP_i/2$. On retaining
only finitely many assignments and leaving $u$ elsewhere the
mean correlation exists by the progression statement of
Proposition~\ref{prop:arith}, since the selection rule depends
only on a fixed finite word. The same count applied to the tail
shows that the limiting sequence also has a mean, with total
loss at most $4\eta$ per letter. Invoke \eqref{eq:abel} and then
let the accuracy improve and $r$ tend to $h$.

For nonattainment below saturation use the strict gap in
Theorem~\ref{thm:main} at the actual entropy, or its upper bound
if the entropy is smaller. At saturation or above, choose a
period $P$ for the site $n=1$ of any proposed Toeplitz sequence.
On $n\equiv1\bmod P$ it is constant. The mean of $a$ there is
zero and the mask has positive relative density there. Indeed the
$b$ sharing a factor with $P$ cannot divide such $n$, and the
remaining tests have relative density $\prod_{(b,P)=1}(1-1/b)>0$
by the same truncation as before. This costs a strictly positive
amount from the full gain in both averaging schemes.
\end{proof}

\subsection{Systems with specification}

We use the following form of specification. For every $\delta>0$
there is $L(\delta)$ such that any finite ordered family of orbit
segments prescribed on disjoint time intervals with at least
$L(\delta)$ free sites between them is traced by one orbit to
within $\delta$ at every prescribed time.

\begin{prop}\label{prop:spec}
If $(X,T)$ has this property, then for every generic $a$ as in
Section~\ref{sec:moving} and every $f\in C(X,\D)$, a single point
$x$ gives the limit $F_f(\nu)$ in both averages for
$\Re(a(n)\ov{f(T^{n-1}x)})$. In particular the supremum for
the sources of Theorem~\ref{thm:general} is $V(\nu,h)$.
\end{prop}

\begin{proof}
Start with a concatenation attaining $F_f(\nu)$ by
Proposition~\ref{prop:moving}. Choose positive $\delta_l$ with
finite sum. Group consecutive pieces, ignoring a finite initial
prefix, into successive finite stages $l\ge1$ so late that all
pieces in stage $l$ have length at least
$2^l(1+L(\delta_l))$. This is possible since the lengths diverge.
Delete the last $L(\delta_l)$ sites from each piece at this
stage. At a stage boundary we also need enough space for the
new accuracy. Choose the first piece of each stage so long that
its \emph{preceding} piece already has length at least
$2^l(1+L(\delta_l))$, and delete $L(\delta_l)$ sites at the
end of that preceding piece too. We can take each stage to
contain at least two pieces. The deleted set has density zero.
At step $l$, trace the previously obtained orbit on the full
prefix up to the gap before stage $l$, and the required segments
of stage $l$, to accuracy $\delta_l$. A limit point of the
successive initial points traces the retained parts of stage $l$
within $\sum_{j\ge l}\delta_j$. The mean error in the observable
tends to zero by uniform continuity, and \eqref{eq:abel} gives
the second conclusion.
\end{proof}

%% file: threshold.tex
\section{Fluctuations on sliding blocks}\label{sec:threshold}

In a long block the number of active positions fluctuates. At
the saturation rate even a small excess over the expected number
can make a perfect reading very unlikely. The same block may
nevertheless cost only a few errors. We now quantify both effects.
All scores in this section are totals over a block unless otherwise
specified.

\subsection{The support process}

Use the amplitude process in \eqref{eq:Bfree} and a fixed phase
group $G$. Write $q$ for its order when finite. Assume that the number $N(H)$
of elements up to $H$ of the multiplicative semigroup generated
by $\cB$, allowing repeated factors, satisfies
\[
 N(H)=H^{\alpha+o(1)},\qquad 0<\alpha<1.
\]
In this section put
\[
 \gamma=\alpha/2,\qquad \beta=1-\gamma,\qquad
 m_j=\sum_{i=1}^H M_{j+i},\qquad
 \sigma_H^2=\var(m_0).
\]
By \cite[Propositions 1.7, 1.8 and Theorem 1.10]{GMR},
\begin{equation}\label{eq:maskclt}
  \sigma_H=H^{\gamma+o(1)},\qquad
  \frac{m_0-\rho H}{\sigma_H}\ \Rightarrow\ Z
\end{equation}
with convergence of all moments, where $Z$ is standard normal.
Indeed, the limiting moments at fixed $H$ in that paper are exactly
those under \eqref{eq:Bfree}, by periodic approximation. The
moment estimates give the stated conclusion since the Gaussian
law is determined by its moments.

When $N$ is regularly varying, that is,
$N(vH)/N(H)\to v^\alpha$ for every $v>0$, the linearly interpolated
centered partial sums of $M_i$ on $[0,2H]$, with time scaled by
$H$ and height by $\sigma_H$, converge in law in $C[0,2]$
to a fractional Brownian motion $W_\gamma$. Its covariance is
\[
 \E W_\gamma(s)W_\gamma(t)=
             \tfrac12(s^{2\gamma}+t^{2\gamma}-|s-t|^{2\gamma}).
\]
To apply \cite[Proposition 1.9 and Theorem 1.14]{GMR} in this
form, first take length $2H$. For each $H$ choose a bound
$X_H\ge e^H$, strictly increasing, so that the law of the mask
of this length at a uniform start up to $X_H$ is within $1/H$
in total variation of the stationary law. The cited theorem
applies along these bounds, since $\log(2H)/\log X_H\to0$.
The normalizer there is asymptotic to $\sigma_{2H}$ by the cited
proposition, and $\sigma_{2H}/\sigma_H\to2^\gamma$.
Rescale time and use the covariance formula. This argument concerns
only the mask. For $\cB=\{p^2:p\text{ prime}\}$ the semigroup
consists of squares, and the same proposition, or
\cite[eq.~(1.1)]{GMR}, gives $\sigma_H\sim\sqrt A\,H^{1/4}$
with the constant of Section~\ref{sec:question}.

\subsection{Fluctuations below the threshold}

For this subsection allow the circle as well as finite $G$.
Put $P=(1-\rho)\delta_0+\rho\delta_1$. Choose $0<h<s(P)$,
so there is a unique $t>0$ with $\rho J(t)=h$. Set
$K=\lfloor e^{hH}\rfloor$. For a list as in
Theorem~\ref{thm:dictionary} with $h_0=h/2$, let $S_j$ be the
maximum score on the block $(A_{j+i})_{i=1}^H$,
or use the balanced rule of \eqref{eq:exp-score} on that block.
All balanced selections in this section are conditional on the
mask. One can, for example, use independent auxiliary randomness
for different starting points given the full source.

\begin{cor}\label{cor:below}
With the preceding notation,
\begin{equation}\label{eq:meanbelow}
             \E S_0=H C(P,h)-\frac{\log H}{2t}+O(1).
\end{equation}
The same estimate holds for the best expected score over all
lists in the disk. If $N$ is regularly varying, then, with
linear interpolation at $v=j/H$, $0\le j\le H$,
\begin{equation}\label{eq:fieldbelow}
 \frac{S_j-H C(P,h)+(\log H)/(2t)}{\sigma_H}
  \ \Rightarrow\ \frac{\ell(t)}t
                  \big(W_\gamma(v+1)-W_\gamma(v)\big)
                      \quad\text{in } C[0,1].
\end{equation}
\end{cor}

\begin{proof}
For $p$ near $\rho$ and $r$ near $h$ let $t'=t'(p,r)$ solve
$pJ(t')=r$ and set
\[
           b(p,r)=\frac{r+p\ell(t')}{t'} .
\]
These functions are smooth since $J'(t)>0$. Differentiation at
the minimizer gives $\partial_p b(\rho,h)=\ell(t)/t$ and
$\partial_r b(\rho,h)=1/t$. Take $p=m_j/H$ and
\[
              r=(\log K-\tfrac12\log H)/H
                        =h-(\log H)/(2H)+O(1/H).
\]
For $p$ in a fixed sufficiently small neighborhood of $\rho$,
the center in Theorem~\ref{prop:interior} becomes
\begin{align*}
 H b(p,r) &=
 H C(P,h)-\frac{\log H}{2t}+\frac{\ell(t)}t(m_j-\rho H)\\
 &\quad+O\left(1+\frac{(m_j-\rho H)^2}H\right).
\end{align*}
For conditional means this expansion with the same error holds
even outside that neighborhood, by the bound $|S_j|\le H$.
It also gives an upper bound for arbitrary lists by the proof
of Theorem~\ref{prop:interior}. Since $\sigma_H^2=o(H)$,
averaging proves \eqref{eq:meanbelow}.

For the functional limit, the maximum of $|m_j-\rho H|/\sigma_H$
over $0\le j\le H$ is tight by the support process limit.
With probability tending to one all blocks are in the stated
neighborhood. Conditional on such a mask, \eqref{eq:two-tails}
and a union bound give errors $O(\log H)$ simultaneously for all
blocks with probability tending to one. These errors are
$o(\sigma_H)$ and the uniform Taylor remainder divided by
$\sigma_H$ tends to zero in probability. Taking the increments of
the support process over one unit of time proves
\eqref{eq:fieldbelow}.
\end{proof}

Thus below saturation, excess active sites contribute at a
positive marginal rate $\ell(t)/t$. We now turn to saturation,
where only a positive excess creates a leading loss.

\subsection{The critical range for a finite phase group}

Take $|G|=q<\infty$ and $d_q=1-\cos(2\pi/q)$.
Use the source $A_i=M_i\xi_i$ and an ordered dictionary
$w_1,w_2,\ldots$ with letters in $\D$. Put
\begin{align}
  K&=K_H(u)=\left\lfloor q^{\rho H+u\sigma_H}\right\rfloor,\nonumber\\
  D_K(j,H)&=m_j-\max_{l\le K}\sum_{i=1}^H
                              \Re(A_{j+i}\ov{w_{l,i}}).
                                                        \label{eq:loss}
\end{align}
We take $H$ large enough that $K\ge1$. The loss vanishes exactly
when some word agrees at every active site.

\begin{thm}\label{thm:field}
For fixed $u\in\R$, the optimal perfect reading probability and
expected loss at $j=0$ satisfy
\begin{align}
  \max_w \Pp(D_K(0,H)=0)&\ \longrightarrow\ \Pp(Z\le u),\nonumber\\
  \min_w \E D_K(0,H)&\ \sim\
       \frac{d_q\log q}{\beta}\frac{\sigma_H}{\log H}
                    \E(Z-u)_+ .                            \label{eq:qloss}
\end{align}
A single ordered list in $G^H$ for each $H$ gives both asymptotics
at every fixed $u$. The same limits are achievable under balanced
selection conditional on the mask, using the actual loss of the
selected word.

If $N$ is regularly varying, the lists can be chosen so that
under the maximum rule in \eqref{eq:loss} or the balanced
selection just described,
\begin{equation}\label{eq:field}
    \frac{\beta\log H}{d_q\log q\,\sigma_H} D_{K_H(u)}(j,H)
    \ \Rightarrow\
       \big(W_\gamma(t+1)-W_\gamma(t)-u\big)_+
\end{equation}
as processes in $C[0,1]$, with linear interpolation at $t=j/H$,
$0\le j\le H$. This holds jointly at any finite collection of
values of $u$.
\end{thm}

We give a more precise statement. Let $a_q$ be the number of
nearest neighbors of $1$ among the other roots, so $a_2=1$ and
$a_q=2$ for $q>2$. Set
\begin{align}
 L&=\log(H/\sigma_H),\qquad
 X_{H,j}=\left(\frac{m_j-\rho H}{\sigma_H}-u\right)_+,\nonumber\\
 \Xi(x)&=x\left(\log\frac{x\log q}{a_q\rho}-1\right)
                       \quad (x>0),\qquad \Xi(0)=0. \label{eq:Xi}
\end{align}
For the lists and the two rules in Theorem~\ref{thm:field},
write $D_K$ for the actual loss under the rule in use.
We will prove
\begin{equation}\label{eq:residual}
   \frac{L^2 D_{K_H(u)}(j,H)}{d_q\log q\,\sigma_H}
             =(L-\log L)X_{H,j}+\Xi(X_{H,j})+o(1).
\end{equation}
The error tends to zero in $L^1$ at $j=0$. Under regular
variation it also tends to zero in probability uniformly over
$0\le j\le H$, jointly at any finite collection of $u$.
The term $\Xi$ sees the number of choices of a minimal error,
which is invisible at leading order. The centering uses the
\emph{observed} count. Replacing $X_{H,0}$ by its normal limit
in the first term of the mean formula to this precision would
require a rate of convergence.

\subsection{An estimate given the mask}

Take $h_0=\rho\log q/2$ in Theorem~\ref{thm:dictionary}.
When $u$ stays bounded the required sizes satisfy
$\log K\ge h_0 H$ for all large $H$. Conditional on the mask, the
probability of perfect reading for any list in the disk is at most
$\min(1,K/q^{m_j})$, by counting the assignments on the active
sites. By \eqref{eq:perfect} our lists read perfectly with
conditional probability tending uniformly to one when
$K/q^{m_j}\to\infty$, even with balancing. This gives the first
conclusion of \eqref{eq:qloss} by \eqref{eq:maskclt}. For example,
separate the counts at distance at least $\sqrt{\sigma_H}$
from $\log_q K$ on either side. The remaining probability tends
to zero by continuity of the normal law.

Write $m=m_j$, $R=\log K-\tfrac12\log H$ and
$\delta=(m\log q-R)_+$. For this mask the difference
between $m$ and the center \eqref{eq:center} is
\begin{equation}\label{eq:ideal-loss}
     D^\circ=d_q\sup_{x>0}\frac{\delta-m\Phi_q(x)}{x},\qquad
   \Phi_q(x)=\log\sum_{\zeta\in G}
                         \exp\big(-x(1-\Re\zeta)/d_q\big).
\end{equation}
This follows from \eqref{eq:center} with $x=d_q t$.
When $R\ge m\log q$ both sides are zero. For all $m$ we have
\begin{equation}\label{eq:delta}
                  0\le D^\circ\le\delta/\log q.
\end{equation}
Indeed the center as a function of $R$ is concave, equals zero
at zero and reaches $m$ at $m\log q$. By \eqref{eq:two-tails}
the difference between the actual loss and $D^\circ$ has
exponential tails uniformly in the mask. In particular its
conditional absolute mean is bounded. For arbitrary lists in
the disk we have the one-sided estimate
$\E(D_K\mid M)\ge D^\circ-O(1)$.

\subsection{Resolving the next term}

First assume $|m-\rho H|\le\sigma_H L^3$. Then
$m\sim\rho H$, $\delta=O(\sigma_H L^3)$ and $\delta^2/m=o(1)$
since $\gamma<1/2$. For $x\ge0$,
\begin{equation}\label{eq:rootexp}
     \Phi_q(x)\ge(\log 2)e^{-x},\qquad
     \Phi_q(x)=a_q e^{-x}+O_q(e^{-2x}).
\end{equation}
For the first estimate keep just the identity and one neighbor,
and use concavity of $\log(1+z)$ for $z\in[0,1]$. For the second,
all other nonzero costs, if present, are at least $2d_q$.
Indeed the ratio for the second step is
$4\cos^2(\pi/q)\ge2$ when $q\ge4$.

If $\delta>0$, in taking the supremum in \eqref{eq:ideal-loss}
one may replace $\Phi_q(x)$ by $a_q e^{-x}$ with error $o(1)$ in
total loss, uniformly in this range of $m$. Wherever either
numerator is positive, $e^{-x}\ll\delta/m$, so $x\ge L/2$ for
large $H$ and the error is $O_q(\delta^2/(mL))$. Differentiating
the simpler expression yields
\begin{equation}\label{eq:w}
  D^\circ=d_q\frac{\delta}{w}+o(1),\qquad
  w-\log w=1+\log(a_q m/\delta),\qquad w>1 .
\end{equation}
In fact the maximum is at $x=w-1$, where
$a_q m(1+x)e^{-x}=\delta$.

Put $y=\delta/(\sigma_H\log q)$. Then
\[
       |y-X_{H,j}|=O_q\big((\log H)/\sigma_H\big).
\]
For $L^{-3}\le y\ll L^3$, put
$c(y)=1+\log(a_q\rho/(y\log q))$. Equation~\eqref{eq:w} gives
\[
       w=L+\log L+c(y)
                   +O\big((\log L)/L+|m/H-\rho|\big).
\]
Indeed the right side of the equation for $w-\log w$ equals
$L+c(y)+O(|m/H-\rho|)$ and $|c(y)|=O(\log L)$. Substitute
$L+\log L+c(y)$ and use that $1-1/w$ is bounded below near
this value. Expanding the reciprocal gives
\begin{equation}\label{eq:wexpand}
 \frac{L^2 y}{w}
    =(L-\log L)y+\Xi(y)
             +O\left(y\left(\frac{(\log L)^2}{L}
                              +|m/H-\rho|\right)\right).
\end{equation}
When $0<y<L^{-3}$ the left side and the two main terms are
all $o(1)$ since $w\ge L/2$. When $y=0$ use $D^\circ=0$.
In the main terms we can replace $y$ by $X_{H,j}$ at uniform
cost $o(1)$ on this range. For $x\log x$ this follows by
integrating $1+\log x$ over intervals of length
$O((\log H)/\sigma_H)$ up to $O(L^3)$.

\subsection{From counts to loss}

At a single start, $\E X_{H,0}^2=O(1)$. Thus the error in
\eqref{eq:wexpand} tends to zero in mean on the range just treated.
For its complement put $U_H'=(m_0-\rho H)/\sigma_H$. By
\eqref{eq:delta}, the contribution of $D^\circ$ multiplied by
$L^2/\sigma_H$ there is
\[
    \ll L^2\E\big[(1+|U_H'|)\ind_{\{|U_H'|>L^3\}}\big]=o(1).
\]
The same argument disposes of the linear term in
\eqref{eq:residual}. Use $|\Xi(x)|\ll 1+x^{3/2}$ and the
second moment bound for the other term. The bounded mean error
between the actual and ideal losses is negligible since
$L^2=o(\sigma_H)$. This proves \eqref{eq:residual} in $L^1$.

By \eqref{eq:maskclt} and uniform integrability,
$\E X_{H,0}\to\E(Z-u)_+$ and
$\E\Xi(X_{H,0})\to\E\Xi((Z-u)_+)$. As $L\sim\beta\log H$,
\eqref{eq:residual} implies the second assertion in
\eqref{eq:qloss}. The one-sided comparison to $D^\circ$ proves
optimality, even up to a bounded difference in expected loss
from the best dictionary in the disk.

Finally suppose $N$ is regularly varying. Tightness of
$\max_{0\le j\le H}|m_j-\rho H|/\sigma_H$ makes the preceding
expansion for $D^\circ$ uniform in probability on all the
blocks. A union bound in \eqref{eq:two-tails} gives simultaneous
errors $O(\log H)$ with probability tending to one at every fixed
finite collection of $u$. This is $o(\sigma_H/L^2)$, proving
\eqref{eq:residual} in the stated uniform sense. The interpolations
of $X_{H,j}$ converge jointly to the indicated positive parts
of increments by the continuous mapping theorem. Interpolating
before or after taking the positive part costs at most
$1/\sigma_H$ since successive counts differ by at most one.
This proves \eqref{eq:field}. It also shows that on subtracting
the first term on the right of \eqref{eq:residual}, the remaining
process converges to $\Xi$ applied to the same positive parts.
Continuity of $\Xi$ on bounded intervals suffices by tightness.

This proves Theorem~\ref{thm:field}. Theorem~\ref{thm:critical}
is its case $q=2$, $\gamma=1/4$. Using $\sqrt A\,H^{1/4}$ in
place of the actual standard deviation in that first-order
statement changes $\log_2 K$ by $o(\sigma_H)$, which the proof
allows. For \eqref{eq:residual} we used the actual standard
deviation throughout.

\subsection{Reading every block in a window}

Suppose $N$ is regularly varying and $G$ has order $q$.
The same dictionary must be used on the $H+1$ blocks, but
one may select a different word on each. Put
$Y(t)=W_\gamma(t+1)-W_\gamma(t)$ for $0\le t\le1$.

\begin{cor}\label{cor:all}
For $K=K_H(u)$ the largest probability of reading all $H+1$
blocks perfectly satisfies
\[
  \max_w\Pp\{ D_K(j,H)=0\text{ for all }0\le j\le H\}
         \ \longrightarrow\ \Pp\Big\{\max_{0\le t\le1}Y(t)\le u\Big\}.
\]
The lists in Theorem~\ref{thm:field} achieve this limit also
under selection balanced on each block given the mask. There
is no requirement of joint independence for these indices.
For the maximum rule
on those lists, the error in \eqref{eq:residual} tends to zero
in probability uniformly in both $0\le j\le H$ and $u$ in any
fixed bounded interval.
\end{cor}

\begin{proof}
Write $m_*=\max_{0\le j\le H}m_j$. If $m_*\ge\log_q K+8\log_q H$,
take the first block realizing this maximum. It is specified by
the mask alone, so conditionally on the mask its probability of
perfect reading is at most $K q^{-m_*}\le H^{-8}$ for every list.
If $m_*\le\log_q K-8\log_q H$, the probability of any failure
on our list is $O((H+1)H^{-2})$ by \eqref{eq:perfect} and a
union bound. No independence between selections is needed.

The variable $(m_*-\rho H)/\sigma_H$ converges in law to
$\max_t Y(t)$. This last variable has no atoms. Indeed
\[
 2\operatorname{Cov}(Y(t),W_\gamma(2))=
     (t+1)^{2\gamma}-t^{2\gamma}
      +(2-t)^{2\gamma}-(1-t)^{2\gamma}
\]
has positive minimum. Write $Y(t)$ as the sum of its projection
on $W_\gamma(2)$ and a continuous Gaussian process independent of
$W_\gamma(2)$. Given the residual process the maximum is a strictly
increasing function of $W_\gamma(2)$. The two conditional bounds
therefore prove the claimed limit since $\log H=o(\sigma_H)$.

For the last assertion take a mesh of step at most $1/H$ with
$O(H)$ points in the interval, including its endpoints.
By \eqref{eq:two-tails} the simultaneous error in total score
from the centers on the mesh and all the blocks is still
$O(\log H)$ with probability tending to one. The deterministic
estimates from \eqref{eq:ideal-loss} to \eqref{eq:wexpand} are
uniform for bounded $u$ and bounded $|m_j-\rho H|/\sigma_H$.
Thus tightness gives the uniform assertion on the mesh.
For each block the loss under the maximum rule is nonincreasing
in $u$, since the lists are nested. Across a mesh interval the
linear term on the right in \eqref{eq:residual} changes by
$O(L/H)$ and the change in the other term is uniformly small in
probability by continuity of $\Xi$ on compact sets and tightness.
Squeezing between the two endpoint losses gives the assertion.
\end{proof}

%% file: references.tex
\par
\subsect{Arithmetic input and assistance}
The theorem about ordinary Chowla correlations used in
Section~\ref{sec:signs} is due to Vojdanovski, with Codex
\cite{V}. His Lean theorem \texttt{OrdinaryChowla.affine}
takes a Dirichlet GRH hypothesis. In addition to the reference
\cite{OAI} used in the paper, there is a route through Alp\"oge's
work with Claude \cite{Alpoge}. We checked the combination in
Lean~4.35.0 with the compact implementation in \cite{Alpoge}.
Use its Riemann hypothesis at modulus one. For a primitive
character of higher modulus, reflect a hypothetical nontrivial
zero to the right of the critical line if necessary, using the
completed functional equation for the inverse character. This
reduces the assertion to the nonvanishing theorem in that
implementation. For the resulting affine Liouville cancellation
the axiom check gave propositional extensionality, classical
choice and quotient soundness. This check concerns the arithmetic
input to the present paper.

OpenAI Codex (GPT-6) provided substantial assistance with the
research, proofs, literature searches, writing, internal review
and preparation of files. No part is claimed to have been
verified and understood by a human. The optimization, dynamical
constructions and limit laws in this paper have not been
formally verified.